\documentclass[10pt,letterpaper]{article}
\usepackage[margin=1.08in,top=1.00in,bottom=1.02in,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric}
\usepackage{lmodern}
\usepackage{microtype}
\definecolor{ink}{HTML}{193F57}
\definecolor{lake}{HTML}{096966}
\definecolor{sand}{HTML}{F7F8FA}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=lake,urlcolor=lake,
 pdftitle={Deterministic Near-Linear Adaptive Depth for Strongly Polynomial Submodular Minimization},
 pdfauthor={Qian Peng and Peiwei Wu}]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\one}{\mathbf 1}
\newcommand{\Otil}{\widetilde{O}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\intr}{\operatorname{int}}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\abs}[1]{\lvert #1 \rvert}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.06em:\kern.06em#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\title{\bfseries Deterministic Near-Linear Adaptive Depth for\\ Strongly Polynomial Submodular Minimization}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 23, 2026; expanded December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We minimize a real-valued submodular function on $n\ge2$ elements in
$O(n\log n)$ deterministic rounds of at most $n+1$ exact value queries each.
The algorithm returns the minimum, a minimizing set and a description
of all minimizers by fixed coordinates and implications. It uses
$O(n^2\log n)$ queries and $O(n^4\log^2 n)$ auxiliary arithmetic operations
and comparisons. The operation count is independent of the values, and
rational replies give polynomial intermediate bit lengths.
Before ordering the next chain of queries, we merge coordinates that must
agree in every minimizer. A deterministic perturbation separates the
remaining coordinates, so each nonterminal batch adds a constraint
to the same localization polytope.

Recovering all minimizers requires $\Omega(n^2)$ queries even with bounded
error, three possible values and a given maximal chain of minimizers.
Two batches and $O(n^2)$ queries suffice for the whole family
whenever the function takes at most four distinct real values. For one
minimizing set in one batch, $n+2$ queries suffice with three values,
whereas four values require exponentially many.
\end{abstract}

\section{Introduction}\label{sec:intro}

A chain of $n+1$ sets, from the empty set to the ground set, can be
evaluated in one parallel round. For submodular minimization this gives a
greedy linear lower bound on every set. There are two difficulties in
turning that observation into an efficient algorithm. How can we choose
the next chain so that every round makes progress, regardless of the
scale of the values? And if a chain certifies the minimum, how much
information is still missing about the sets that attain it?

Let $V$ have $n$ elements. A function $f\colon 2^V\to\R$ is
\emph{submodular} if
\[
 f(X)+f(Y)\ge f(X\cup Y)+f(X\cap Y)\qquad(X,Y\subseteq V).
\]
In each round we submit a list of subsets before receiving any of their
values. The oracle returns the exact value of $f$ on each subset.
\emph{Depth} counts rounds, \emph{width} is the largest list size, and
\emph{query complexity} counts all entries of all lists. We charge
separately for local work, which may be sequential. In particular, the
depth bound concerns access to the oracle.

\begin{theorem}[Strongly polynomial minimization]\label{thm:main}
For every $n\ge2$ there is a deterministic algorithm which, for every
submodular $f\colon 2^V\to\R$, returns $\min f$, a set attaining it and
sets $L,U,\mathrm{Req}(u)\subseteq V$ for $u\in V$ such that
\[
 S\in\arg\min f
 \quad\Longleftrightarrow\quad
 L\subseteq S\subseteq U \quad\text{and}\quad
 \mathrm{Req}(u)\subseteq S\ \text{for every }u\in S .
\]
It uses $O(n\log n)$ rounds of width at most $n+1$, hence $O(n^2\log n)$
queries, and $O(n^4\log^2 n)$ exact arithmetic operations and comparisons.
On rational replies of at most $\ell$ bits each, every intermediate rational
has bit length polynomial in $n$ and $\ell$.
\end{theorem}

The arithmetic operations are addition, subtraction, multiplication and
division. No range bound or separation between distinct values is required.
Fast matrix multiplication reduces the work to $O(n^{\omega+1+\varepsilon})$
for each fixed $\varepsilon>0$ (\cref{rem:fmm}). For $n=0,1$ one batch
suffices by inspection.

\subsection{What the output costs}

For unrestricted values, Chakrabarty, Graur, Jiang and Sidford
\cite[Theorems 1.2 and 4.4]{CGJS22} give an $\Omega_a(n/\log n)$ round
lower bound even for randomized search for one minimizer with polynomial
width $n^a$ and constant success probability. For fixed $a>1$ our width
fits this model for all sufficiently large $n$ (use their exponent
$\max\{2,a\}$). The gap in this comparison is $O_a(\log^2 n)$.

For the full family there is a stronger obstruction at linear width.
Even if all prefixes in a given order are known to minimize $f$,
$\Omega(n^2)$ further queries are necessary in the worst case
(\cref{thm:quadratic}). This improves the $\Omega(n^2/\log n)$
deterministic bound of Harvey~\cite[Theorem 5.11]{Harvey08} for the
general value-oracle problem. At width $n+1$ both the query and round
bounds of \cref{thm:main} are therefore within a factor $O(\log n)$ of
optimal for this output. The hard instances all have the same minimum
and share a minimizing set.

In fact, three possible values suffice to separate the output tasks.
\Cref{tab:three} summarizes \cref{sec:output,sec:small}. The promise is
on the number of distinct real values. Their magnitudes and gaps need
not be known. In the table, a one-batch algorithm may output a set it
never queried. At four values the one-batch cost of finding one
minimizer rises to $\Theta(2^n)$, while the two-batch bounds stay the same
(\cref{thm:four}). For any fixed $d\ge4$ distinct values, the same
approach recovers the family in two batches using $O_d(n^{d-2})$
queries (\cref{cor:levels}).

\begin{table}[ht]
\centering
\caption{Worst-case query complexity for at most three distinct values.
Upper bounds are deterministic. Lower bounds allow error $1/3$ on each
input. There is no separate width cap.}\label{tab:three}
\smallskip
\begin{tabular}{@{}lccc@{}}
\toprule
Output & One batch & At most two batches & Any depth\\
\midrule
One minimizing set & $\Theta(n)$ & $\Theta(n)$ & $\Theta(n)$\\
Minimum value & $\Theta(2^n)$ & $\Theta(n)$ & $\Theta(n)$\\
All minimizers & $\Theta(2^n)$ & $\Theta(n^2)$ & $\Theta(n^2)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The role of adaptivity}

The Lov\'asz extension connects submodular minimization to convex
optimization~\cite{Lovasz,GLS}. Jiang~\cite[Corollary 1.3(b) and
Theorem 1.7(b)]{Jiang23} gives the randomized $O(n\log n)$
separation-call benchmark with exponential local computation and states
an $O(n^2\log n)$ evaluation bound for submodular minimization.
A greedy subgradient costs one prefix batch. There is a subtlety in the
stopping rule, since such a vector can be nonzero at a minimizer.
Jiang, Lee, Song and Zhang~\cite[Remark 6.13]{JLSZ} discuss the distinction
from an oracle that recognizes every minimizer. Our stopping test is a
direct consequence of the prefix values.

Strongly polynomial methods include the combinatorial algorithms
of Schrijver~\cite{Schrijver} and Iwata, Fleischer and Fujishige~\cite{IFF}
and the geometric algorithms of~\cite{LSW,DVZ,JLSZ}.
The closest comparison is Ene and Nguy\~{\^e}n~\cite{EN26}.
They obtain $O(n^2\log n)$ value queries for one minimizer, with
$\Otil(n^3)$ randomized work or $\Otil(n^{\omega+1})$ deterministic
work. Their cutting-plane method runs through contractions without a
restart. Its $O(n\log n)$ separation calls \cite[Theorem 14]{EN26}
account for only part of the value queries. In step 5 of their algorithm
\cite[\S8]{EN26}, one certificate can initiate successive arc extractions,
with the next decision depending on the updated graph. The analysis
allows $O(n^2)$ extractions with $O(\log n)$ evaluations each.
This accounts for total queries but leaves the number of adaptive
batches unresolved. We dispense with this sequence of searches.

The round lower bounds of Balkanski and Singer~\cite{BS20} and
Chakrabarty, Chen and Khanna~\cite{CCK} preceded~\cite{CGJS22}.
Bounds depending on the value range can give smaller depth.
For integer values in $[-M,M]$ with $f(\varnothing)=0$,
\cite[Theorems 1.3 and 1.4]{CGJS23} gives
$\Otil(n^{1/3}M^{2/3})$ rounds or two rounds with $O(n^{M+1})$
queries for one minimizer. Our companion paper~\cite{PW26} gives a
randomized algorithm for all minimizers with depth
$O(\sqrt n\,\log^{13/4}(n+2)\min\{(n+2)^2,3+\lceil\log_{n+2}(2M)\rceil\})$
and polynomial width for $M\ge1$. It also obtains the near-linear round
lower bound already at $\log_2 M=\Theta_a(n/\log n)$.
For one minimizing set with unrestricted local work, Zhu
\cite[Theorem 19.2]{Zhu26} proposes a randomized subquadratic query bound.
The quadratic obstruction here concerns the full family.

\subsection{Choosing a chain before asking for values}\label{sec:overview}

Consider a single arc $u\to v$. Its cut function charges $W>0$ precisely
when $u$ belongs to the queried set and $v$ does not. If $u$ precedes $v$,
the chain sees a run of values $W$. If $v$ comes first, all answers are
zero, just as for the identically zero function. The second order certifies
optimality, but the answers do not reveal the implication. Nor may we
identify $u$ with $v$, since $\{v\}$ is optimal.

We separate the tasks of enforcing equalities and learning implications.
A single polytope in $\R^n$ contains the origin and every minimizing
indicator. At a sufficiently central point, a short direction $e_p-e_q$
in the dual local norm forces equality of these two coordinates in
every minimizing indicator. We merge their blocks, keeping the polytope,
center and barrier unchanged. Only one representative per block will
occur in the next linear inequality.

For the surviving pairs, a lower bound on dual length gives a direction
of perturbation for each pair separately. We need one point that works
for all pairs. A balanced tree combines scaled inverse-metric columns.
Each pair carries a weight that increases when a join nearly cancels its
projection. Bounding total weight at each level makes the loss along
every path polynomial. Sorting the perturbed coordinates now gives a
chain with an inverse-polynomial gap at every step.

Subtract the smallest answer and lower the two endpoint values to zero.
If the proper prefix excesses all vanish, the greedy inequality proves
optimality. Otherwise the normalized greedy vector pairs with the query
point as half a weighted average of the consecutive gaps. This estimate
survives rounding, independently of the oracle values. Each such batch
adds one row and increases the minimum of a normalized barrier by an
absolute constant. Evaluation at the origin bounds the total increase.
We use the $\mu$-enlargement described in~\cite[Eq.~(8) and
Lemma 3.2]{DVZ} and the full-space barrier approach of~\cite{EN26}.
The estimates for the row insertion and for rational recentering are
proved below.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  box/.style={draw=ink,rounded corners=2pt,fill=sand,align=center,
  font=\small,text width=3.9cm,minimum height=10.2mm,inner sep=3pt},
  ask/.style={box,draw=lake,fill=lake!7},
  arr/.style={-{Stealth[length=2mm]},thick,ink}]
  \node[box] (merge) at (0,0) {Merge agreeing blocks\\Keep $K$ and $z$ fixed};
  \node[box] (sep) at (5.25,0) {Separate and order\\representatives};
  \node[ask] (batch) at (10.5,0) {Query $k+1$ prefixes\\Compute excess $S$};
  \node[box] (cut) at (5.25,-1.95) {Round and insert a row\\Gain at least $1/1024$};
  \node[box] (center) at (0,-1.95) {Restore certification\\by rounded descent};
  \node[ask] (decode) at (10.5,-1.95) {Recover implications\\Restore endpoint values};
  \draw[arr] (merge) -- (sep);
  \draw[arr] (sep) -- (batch);
  \draw[arr] (batch.south west) -- node[above,sloped,font=\scriptsize]{$S>0$} (cut.north east);
  \draw[arr] (cut) -- (center);
  \draw[arr] (center) -- (merge);
  \draw[arr] (batch) -- node[right,font=\scriptsize]{$S=0$} (decode);
\end{tikzpicture}
\caption{Only the two shaded steps on the right use the value oracle.
The loop starts at the top left. A nonterminal pass uses one batch,
even when several blocks merge.}\label{fig:circuit}
\end{figure}

Once the chain is terminal, the zero sets of the lowered function are
the tight sets of a greedy extreme base. We schedule the classical
partial-order construction~\cite{BCT85} in parallel. The downward sweep
uses linear width. With larger batches a balanced recursion takes only
$\lceil\log_2 k\rceil$ rounds on $k$ blocks (\cref{prop:balanced}).
Lean~4 verifies the adaptive oracle guarantee for the downward-sweep
strategy. \Cref{sec:scope} specifies its scope.

\section{A chain as a certificate or a cut}\label{sec:round}

We use natural logarithms unless the base is indicated. A tilde on $O$ suppresses powers of $\log(n+2)$.
Fix an indexing of $V$ by $1,\ldots,n$ to break ties. For $v\in\R^n$ and a symmetric positive definite matrix $H\succ 0$, we write $\norm{v}_H=(v^THv)^{1/2}$. The standard basis vectors of $\R^n$ are $e_1,\dots,e_n$. For any subset $S\subseteq V$, let $\chi_S\in\{0,1\}^n$ denote its indicator vector.

The algorithm maintains a partition $\mathcal{B}=\{C_1,\dots,C_k\}$ of $V$ into $k\ge 1$ nonempty blocks, each equipped with a designated representative $p_r\in C_r$, together with a full-dimensional polytope $K\subseteq\R^n$ satisfying the following two invariants.
\begin{enumerate}[label=(\textbf{I\arabic*}),leftmargin=2.8em]
\item\label{inv:origin} $0\in\intr(K)$ and $K\subseteq[-1,1]^n$.
\item\label{inv:min} For \emph{every} minimizer $S_*$ of $f$, its indicator $\chi_*\coloneqq\chi_{S_*}$ belongs to $K$ and is constant on every block $C\in\mathcal{B}$ (i.e., $S_*\cap C\in\{\varnothing,C\}$).
\end{enumerate}

Initially, $K=[-1,1]^n$ and $\mathcal{B}=\{\{i\}:i\in V\}$ consists of singleton blocks, which trivially satisfy \ref{inv:origin}--\ref{inv:min}. For any subset of blocks $X\subseteq\mathcal{B}$, define the induced block function
\[
 F(X)\coloneqq f\!\left(\bigcup_{C\in X} C\right).
\]
Because taking unions of blocks commutes with union and intersection, $F\colon 2^{\mathcal{B}}\to\R$ is submodular. By invariant~\ref{inv:min}, the map $X\mapsto\bigcup_{C\in X}C$ is a bijection between the minimizers of $F$ and the minimizers of $f$, and in particular $\min_{X\subseteq\mathcal{B}}F(X)=\min_{S\subseteq V}f(S)$.

Suppose there are $k=\abs{\mathcal{B}}\ge 1$ current blocks and we are given a point $x\in K$ whose representative coordinates $x_p$ ($p$ a representative) are pairwise separated by at least $\delta\in(0,1]$. Order the blocks $C_1,\dots,C_k$ with representatives $p_1,\dots,p_k$ so that
\[
 x_{p_1}>x_{p_2}>\dots>x_{p_k},\qquad x_{p_j}-x_{p_{j+1}}\ge\delta\quad (1\le j\le k-1).
\]
Define the prefix sets $P_0\coloneqq\varnothing$ and $P_j\coloneqq\{C_1,\dots,C_j\}$ for $1\le j\le k$. In a single parallel round of width $k+1\le n+1$, query $F(P_0),F(P_1),\dots,F(P_k)$. Let
\[
 c\coloneqq\min_{0\le j\le k} F(P_j),\qquad
 h(X)\coloneqq\begin{cases}
 0 & \text{if } X=\varnothing \text{ or } X=P_k,\\
 F(X)-c & \text{otherwise.}
 \end{cases}
\]

\begin{lemma}[Endpoint-lowered greedy inequality]\label{lem:greedy}
The function $h\colon 2^{\mathcal{B}}\to\R$ is submodular, satisfies $h(X_*)\le 0$ for every minimizer $X_*$ of $F$, and satisfies $h_j\coloneqq h(P_j)\ge 0$ for all $0\le j\le k$. Setting $g_j\coloneqq h_j-h_{j-1}$ for $1\le j\le k$, every block subset $X\subseteq\mathcal{B}$ obeys
\begin{equation}\label{eq:greedy}
 \sum_{j\colon C_j\in X} g_j \le h(X).
\end{equation}
\end{lemma}

\begin{proof}
Start with $F-c$. Its endpoint values are nonnegative.
For incomparable $A,B$, lowering these values to zero can only decrease
the right side of the submodular inequality. For comparable sets the
inequality remains an identity. This is the endpoint modification of
\cite[Eq.~(8)]{DVZ} applied after normalizing $F$ by $F(\varnothing)$,
with $\mu=F(\varnothing)-c$.

For any minimizer $X_*$ of $F$, we have $F(X_*)\le c$, hence $h(X_*)\le 0$ whether or not $X_*\in\{\varnothing,P_k\}$. Also $h_0=h_k=0$, and $h_j=F(P_j)-c\ge 0$ for $1\le j\le k-1$. Finally, for any $X\subseteq\mathcal{B}$ and any $j\in\{1,\dots,k\}$ with $C_j\in X$, applying submodularity of $h$ to $(P_{j-1}\cap X)\cup\{C_j\}$ and $P_{j-1}$ (whose union is $P_j$ and intersection is $P_{j-1}\cap X$) gives
\[
 h\big((P_{j-1}\cap X)\cup\{C_j\}\big)-h(P_{j-1}\cap X)\ge h(P_j)-h(P_{j-1})=g_j.
\]
Summing this inequality over all $j$ with $C_j\in X$ telescopes the left-hand side from $h(\varnothing)=0$ to $h(X)$, establishing~\eqref{eq:greedy}.
\end{proof}

Let $S\coloneqq\sum_{j=1}^{k-1} h_j\ge 0$. If $S=0$, then $h_j=0$ for every $0\le j\le k$, so $g_j=0$ for all $j$ and~\eqref{eq:greedy} yields $h(X)\ge 0$ for all $X\subseteq\mathcal{B}$. Hence $F(X)\ge c$ for every $X\subseteq\mathcal{B}$, certifying that $c$ is the exact minimum of $f$, attained by at least one queried prefix $P_j$. This covers $k=1$, where the sum is empty.

Now suppose $S>0$ (which requires $k\ge 2$). Lift the greedy vector to the representative coordinates and divide by $2S$. Setting $d_j\coloneqq e_{p_j}-e_{p_{j+1}}$ and using $h_0=h_k=0$, summation by parts yields
\begin{equation}\label{eq:b0}
 b_0\coloneqq \frac{1}{2S}\sum_{j=1}^k g_j e_{p_j}
    = \frac{1}{2}\sum_{j=1}^{k-1} \frac{h_j}{S}\,d_j.
\end{equation}
Because every minimizing indicator $\chi_*$ is constant on blocks and corresponds to a minimizer $X_*$ of $F$, \cref{lem:greedy} gives $b_0^T\chi_*=\frac{1}{2S}\sum_{j:C_j\in X_*}g_j\le\frac{1}{2S}h(X_*)\le 0$. Meanwhile, $b_0^Tx=\frac{1}{2}\sum_{j=1}^{k-1}(h_j/S)(x_{p_j}-x_{p_{j+1}})\ge\delta/2$. Only the relative weights of the consecutive gaps enter this lower bound.

To keep all cutting-plane coefficients short dyadic rationals, let $T$ be the least power of two satisfying $T\ge 16n/\delta$, and define
\[
 w_j\coloneqq \frac{\lfloor T h_j/S\rfloor}{T}\quad (1\le j\le k-1),\qquad
 b\coloneqq \frac{1}{2}\sum_{j=1}^{k-1} w_j d_j.
\]

\begin{lemma}[Short rational prefix cut]\label{lem:cut}
Suppose $S>0$ and $\delta\in(0,1]$. The vector $b$ satisfies $\norm{b}_1\le 1$, $\sum_{r=1}^n b_r=0$, and
\begin{equation}\label{eq:cut}
 b^Tx\ge \frac{\delta}{3},\qquad b^T\chi_*\le \frac{\delta}{32}
 \qquad\text{for every minimizer } S_* \text{ of } f.
\end{equation}
Each integer $\lfloor T h_j/S\rfloor$ is computed by binary search over $\{0,1,\dots,T\}$ using $O(\log(n/\delta))$ comparisons of the form $aS\le T h_j$.
\end{lemma}

\begin{proof}
Since $0\le w_j\le h_j/S$ and $\norm{d_j}_1=2$, we have $\norm{b}_1\le\frac{1}{2}\sum_{j=1}^{k-1}w_j\cdot 2\le\sum_{j=1}^{k-1}h_j/S=1$, and $d_j^T\one=0$ implies $b^T\one=0$. Because $h_j/S-1/T<w_j\le h_j/S$ and $k-1<n$,
\[
 \sum_{j=1}^{k-1} w_j > 1-\frac{n}{T}\ge 1-\frac{\delta}{16}\ge\frac{15}{16}.
\]
Since $w_j\ge 0$ and $d_j^Tx=x_{p_j}-x_{p_{j+1}}\ge\delta$, we obtain $b^Tx\ge\frac{\delta}{2}\cdot\frac{15}{16}>\delta/3$. For any minimizer $S_*$, its indicator $\chi_*\in\{0,1\}^n$ obeys $\abs{d_j^T\chi_*}\le 1$, so
\[
 b^T\chi_* = b_0^T\chi_* + (b-b_0)^T\chi_*
 \le 0 + \frac{1}{2}\sum_{j=1}^{k-1}\left(\frac{h_j}{S}-w_j\right)\abs{d_j^T\chi_*}
 < \frac{k-1}{2T} < \frac{n}{2T}\le\frac{\delta}{32}.
\]
Finally, $0\le h_j/S\le 1$, so $\lfloor Th_j/S\rfloor\in\{0,\dots,T\}$ is found by binary search testing $aS\le T h_j$ in $\lceil\log_2(T+1)\rceil=O(\log(n/\delta))$ comparisons.
\end{proof}

During localization only the rounded weights of a nonterminal batch
are passed to the geometry. Even their computation compares linear
combinations of replies. The terminal batch also supplies the exact
values needed for recovery.

\begin{example}[A directed cut]\label{ex:dircut}
For the arc $u\to v$ of the introduction, suppose $u$ precedes $v$
by $s$ positions. The $s$ intervening prefix excesses equal $W$ and
the others vanish. Thus $S=sW$ and \eqref{eq:b0} gives
$(e_u-e_v)/(2s)$ for every $W>0$. Reversing the two elements gives
$S=0$. A terminal batch can therefore leave an implication undetected.
\end{example}

\section{The local metric and agreement of coordinates}\label{sec:metric}

Write the current polytope $K$ as the intersection of $m\ge 2n$ linear inequalities
\[
 K = \{y\in\R^n : a_i^T y \le \rho_i \text{ for } 1\le i\le m\},
\]
always retaining the $2n$ cube inequalities $\pm e_r^T y\le 1$ ($1\le r\le n$). Every row satisfies $\rho_i>0$ and $\norm{a_i}_1\le 1$. Fix the absolute constants
\[
 \lambda\coloneqq \frac{1}{16},\qquad \tau\coloneqq\eta\coloneqq 2^{-16},\qquad B\coloneqq 64m.
\]
For any strictly interior point $z\in\intr(K)$, define the slacks, scaled constraint matrix, local metric matrix, and normalized hybrid barrier by
\begin{equation}\label{eq:barrier}
\begin{aligned}
 s_i(z)&\coloneqq \rho_i-a_i^T z,\qquad
 A(z)_{i,:}\coloneqq \frac{a_i^T}{s_i(z)},\qquad
 H(z)\coloneqq A(z)^T A(z),\\
 \Psi(z)&\coloneqq \frac{1}{2}\log\det H(z)-\lambda\sum_{i=1}^m\log\frac{s_i(z)}{\rho_i}.
\end{aligned}
\end{equation}
Because the $2n$ cube rows are always present and $(1-t)^{-2}+(1+t)^{-2}=\frac{2(1+t^2)}{(1-t^2)^2}\ge 2$ for all $\abs{t}<1$, every interior point satisfies $H(z)\succeq 2I$ (and hence $H(z)^{-1}\preceq\frac{1}{2}I$).

\begin{definition}[Certified center]\label{def:center}
A strictly feasible point $z\in\intr(K)$ is a \emph{certified center} of $K$ if
\begin{equation}\label{eq:cert}
 \norm{\nabla\Psi(z)}_{H(z)^{-1}}\le\tau.
\end{equation}
\end{definition}

For the initial cube $K=[-1,1]^n$, the origin $z=0$ has $H(0)=2I$ and $\nabla\Psi(0)=0$ by symmetry, so $z=0$ is a certified center. The logarithms in~\eqref{eq:barrier} are used only in the analysis. The gradient, Hessian, and certification test~\eqref{eq:cert} are purely rational functions of $z$.

\begin{lemma}[Barrier derivatives, convexity, and unique minimum]\label{lem:hessian}
At any $z\in\intr(K)$, suppress the argument $z$ and let $\Pi\coloneqq A H^{-1} A^T$ and $\ell_i\coloneqq \Pi_{ii}$. Then $\Pi$ is a symmetric orthogonal projection of rank $n$ (so $0\le\ell_i\le 1$, $\sum_{i=1}^m\ell_i=n$, and $\sum_{j=1}^m\Pi_{ij}^2=\ell_i$), and for every $v\in\R^n$ with $u\coloneqq Av$,
\[
 \nabla\Psi = A^T(\ell+\lambda\one),\qquad
 v^T\nabla^2\Psi\,v = 3\sum_{i=1}^m \ell_i u_i^2 - 2\sum_{i,j=1}^m \Pi_{ij}^2 u_i u_j + \lambda\norm{u}_2^2.
\]
Consequently, $\frac{1}{2}\log\det H(z)$ is convex on $\intr(K)$, the full Hessian obeys
\begin{equation}\label{eq:hess}
 \lambda H(z) \preceq \nabla^2\Psi(z) \preceq (5+\lambda) H(z),
\end{equation}
and $\Psi$ attains a unique minimum $\Phi\coloneqq\min_{y\in\intr(K)}\Psi(y)$ in $\intr(K)$.
\end{lemma}

\begin{proof}
Along the line $z(t)=z+tv$, we have $s_i(z+tv)=s_i(1-t u_i)$, so
\[
 H(z+tv)=\sum_{i=1}^m (1-t u_i)^{-2} A_{i,:}^T A_{i,:}.
\]
Differentiating at $t=0$ gives $H'=2A^T\diag(u)A$ and $H''=6A^T\diag(u^2)A$ (with $u^2$ taken entrywise). Using $(\log\det H)'=\tr(H^{-1}H')$ and $(H^{-1})'=-H^{-1}H'H^{-1}$, the first two directional derivatives of $\Psi_1(z)=\frac{1}{2}\log\det H(z)$ are
\[
 D\Psi_1(z)[v]=\tr(\Pi\diag(u))=\sum_{i=1}^m \ell_i u_i,
\]
and
\[
 D^2\Psi_1(z)[v,v] = \frac{1}{2}\tr(H^{-1}H'') - \frac{1}{2}\tr(H^{-1}H'H^{-1}H')
 = 3\sum_{i=1}^m \ell_i u_i^2 - 2\sum_{i,j=1}^m \Pi_{ij}^2 u_i u_j.
\]
For the logarithmic term $\Psi_2(z)=-\lambda\sum_i\log(s_i(z)/\rho_i)$, we have $D\Psi_2(z)[v]=\lambda\sum_i u_i$ and $D^2\Psi_2(z)[v,v]=\lambda\norm{u}_2^2$. Adding the two gives the displayed formulas for $\nabla\Psi$ and $v^T\nabla^2\Psi\,v$.

Since $\Pi$ is a symmetric projection, $\sum_j \Pi_{ij}^2=(\Pi^2)_{ii}=\ell_i$. Applying $2\abs{u_i u_j}\le u_i^2+u_j^2$ gives
\[
 \left\lvert 2\sum_{i,j=1}^m \Pi_{ij}^2 u_i u_j \right\rvert
 \le \sum_{i,j=1}^m \Pi_{ij}^2(u_i^2+u_j^2) = 2\sum_{i=1}^m \ell_i u_i^2.
\]
Hence $\sum_i\ell_i u_i^2 \le D^2\Psi_1(z)[v,v] \le 5\sum_i\ell_i u_i^2\le 5\norm{u}_2^2$, proving convexity of $\Psi_1$ and~\eqref{eq:hess}.

Because $K\subseteq[-1,1]^n$ is compact, $\log\det H(z)\ge n\log 2$ is bounded below, each slack is bounded above by $\rho_i+\norm{a_i}_1\le\rho_i+1$, and at least one $-\log(s_i(z)/\rho_i)$ diverges to $+\infty$ as $z\to\partial K$. Strict convexity~\eqref{eq:hess} then ensures a unique interior minimizer achieving $\Phi$.
\end{proof}

\begin{lemma}[Outer Dikin radius and slack floor]\label{lem:outer}
At any certified center $z\in\intr(K)$, every $y\in K$ satisfies
\begin{equation}\label{eq:outer}
 \norm{y-z}_{H(z)} \le B = 64m.
\end{equation}
In particular, applying~\eqref{eq:outer} to $y=0\in K$ yields $s_i(z)\ge \rho_i/(1+B)$ for every $1\le i\le m$.
\end{lemma}

\begin{proof}
Set $u\coloneqq A(z)(y-z)$ and $t\coloneqq\norm{u}_2=\norm{y-z}_{H(z)}$. Because $y\in K$, every coordinate obeys $u_i=(a_i^Ty-\rho_i+s_i(z))/s_i(z)\le 1$. Writing $u_i^+=\max(u_i,0)\le 1$ and $\abs{u_i}=2u_i^+-u_i$, we obtain
\[
 \lambda t \le \lambda\norm{u}_1 \le \sum_{i=1}^m (\ell_i+\lambda)\abs{u_i}
 = 2\sum_{i=1}^m (\ell_i+\lambda)u_i^+ - \nabla\Psi(z)^T(y-z)
 \le 2(n+\lambda m)+\tau t,
\]
where the last step uses $\sum_i\ell_i=n$ and Cauchy--Schwarz with~\eqref{eq:cert}. Using $2n\le m$ gives $(\lambda-\tau)t\le (1+2\lambda)m$. Since $1+2\lambda=9/8$ and $64(\lambda-\tau)=4-2^{-10}>9/8$, we conclude $t\le 64m=B$. For $y=0$, we have $\abs{a_i^Tz}/s_i(z)=\abs{u_i}\le t\le B$, so $\rho_i=s_i(z)+a_i^Tz\le(1+B)s_i(z)$.
\end{proof}

\paragraph{Agreement merge rule.}
At a certified center $z$, for any two current block representatives $p,q$, test the rational inequality
\begin{equation}\label{eq:merge}
 (e_p-e_q)^T H(z)^{-1}(e_p-e_q) < \frac{1}{16B^2}.
\end{equation}

\begin{lemma}[Soundness of agreement merging]\label{lem:merge}
If~\eqref{eq:merge} holds at a certified center $z$, then $(\chi_*)_p=(\chi_*)_q$ for every minimizer $S_*$ of $f$. Merging the blocks of $p$ and $q$ (retaining either representative) preserves invariants~\ref{inv:origin}--\ref{inv:min} without modifying $K$, $\Psi$, or $z$.
\end{lemma}

\begin{proof}
By invariants~\ref{inv:origin}--\ref{inv:min}, both $0$ and $\chi_*$ belong to $K$. \cref{lem:outer} and the triangle inequality give $\norm{\chi_*}_{H(z)}\le\norm{\chi_*-z}_{H(z)}+\norm{0-z}_{H(z)}\le 2B$. By Cauchy--Schwarz and~\eqref{eq:merge},
\[
 \abs{(\chi_*)_p-(\chi_*)_q}
 = \abs{(e_p-e_q)^T\chi_*}
 \le \norm{e_p-e_q}_{H(z)^{-1}}\,\norm{\chi_*}_{H(z)}
 < \frac{1}{4B}\cdot 2B = \frac{1}{2}.
\]
Because $(\chi_*)_p,(\chi_*)_q\in\{0,1\}$, they must coincide. Merging their blocks therefore preserves~\ref{inv:min}, while $K$ and $z$ are unchanged.
\end{proof}

In each round, we scan the current representatives in increasing index order, merging each representative into the first retained representative with which it satisfies~\eqref{eq:merge}, or retaining it otherwise. Upon completion, no two surviving representatives satisfy~\eqref{eq:merge}. The block equalities need hold only on minimizing indicators. Merging changes which subsets are queried and how the cut is lifted.

\section{Separating the surviving coordinates}\label{sec:sep}

A separate perturbation for each pair would not specify a chain.
At a join of two perturbations, simply forbidding a fixed small
interval for each of $O(n^2)$ pairs could cost a polynomial factor
at every level. The weights below charge only the pairs that actually
lose projection and allow their losses to telescope.

Suppose $k\ge 2$ blocks survive the merge test~\eqref{eq:merge} at a certified center $z\in\intr(K)$. Arbitrary tie-breaking among coordinates of $z$ would provide no quantitative lower bound on consecutive gaps. We therefore perturb $z$ inside the local ball $\{x:\norm{x-z}_{H(z)}\le\eta\}$ so that all surviving representative coordinates are separated by an explicit inverse polynomial in $n$ and $m$. Define
\begin{equation}\label{eq:delta}
 D\coloneqq n^2\cdot 16^{\lceil\log_2 n\rceil+1},\qquad
 \delta\coloneqq \frac{\eta}{32 n B^2 D^2}.
\end{equation}
Notice that for $n\ge 2$ we have $2^{\lceil\log_2 n\rceil}<2n$, hence $D\le 256 n^6$, and $\delta\in(0,1)$.

\begin{proposition}[Deterministic coordinate separation]\label{prop:sep}
Given $H(z)^{-1}$ at a certified center $z$ and $k\ge 2$ surviving representatives none of whose pairs satisfy~\eqref{eq:merge}, there is a deterministic algorithm using $\Otil(n^2)$ arithmetic operations and comparisons (after $H(z)^{-1}$ is computed) that produces a point $x\in\intr(K)$ satisfying
\[
 \norm{x-z}_{H(z)}\le\eta\qquad\text{and}\qquad \abs{x_p-x_q}\ge\delta
 \quad\text{for all distinct surviving representatives } p,q.
\]
\end{proposition}

\begin{proof}
Construct $n$ leaves $v_i\coloneqq(\eta/n)H(z)^{-1}e_i$ for $1\le i\le n$. Since $H(z)\succeq 2I$, we have $e_i^T H(z)^{-1}e_i\le 1/2<1$, so $\norm{v_i}_{H(z)}\le\eta/n$. For every unordered pair $\{p,q\}$ of distinct surviving representatives, set $d=e_p-e_q$. Because~\eqref{eq:merge} failed,
\[
 \abs{d^T v_p}+\abs{d^T v_q} \ge \abs{d^T(v_p-v_q)} = \frac{\eta}{n}\,d^T H(z)^{-1} d \ge \frac{\eta}{16 n B^2}.
\]
Assign the pair $\{p,q\}$ to whichever of the two leaves $v_p,v_q$ maximizes $\abs{d^T v_i}$ (breaking ties by index), giving an initial designated projection of magnitude at least $\eta/(32 n B^2)$ and initial weight $w=1$. The total initial weight across all leaves is $\binom{k}{2}<n^2$.

Combine the $n$ leaves in a balanced binary tree of $\lceil\log_2 n\rceil$ levels, pairing consecutive nodes at each level and carrying any unpaired node directly to the next level. Finally, perform one additional root join combining $z$ (left child, carrying no pairs) with the tree root $v$ (right child, carrying all $\binom{k}{2}$ pairs).

\emph{Joining rule.} Suppose a node combines a left vector $l$ and a right vector $r$, carrying disjoint pair sets whose total incoming weight is $W$. If $W=0$, choose $t=1/2$ and output $l+tr$. Otherwise, let $K_0$ be the smallest integer with $2^{K_0}>16W$, and let $G\coloneqq 2^{K_0+1}$. Consider the uniform dyadic grid $t_j=(G+j)/(2G)\in[1/2,1)$ for $0\le j<G$. For each incoming pair $d=e_p-e_q$ of weight $w$, set $a\coloneqq d^T l$, $b'\coloneqq d^T r$, and let $c_d>0$ be its designated projection magnitude in its originating child ($c_d=\abs{a}$ if from $l$, $c_d=\abs{b'}$ if from $r$). At grid point $t$, assign this pair the charge
\begin{equation}\label{eq:charge}
 w\left(1+\sum_{h=0}^{K_0-1} 2^h\,\one_{\,\abs{a+t b'}<4^{-h}c_d}\right).
\end{equation}

We claim that at least one grid point $t_j$ has total charge at most $16W$. Averaging~\eqref{eq:charge} uniformly over the $G$ grid points $t_j$, bound the $h=0$ indicator fraction trivially by $1$. For any $h\ge 1$, if the event $\abs{a+tb'}<4^{-h}c_d$ occurs at any $t\in[1/2,1)$, then $\abs{b'}\ge\frac{3}{4}c_d$. This holds identically if the right child was designated ($c_d=\abs{b'}$), and otherwise follows from the triangle inequality since $t<1$ implies $\abs{b'}>t\abs{b'}\ge\abs{a}-\abs{a+tb'}>(1-1/4)c_d$. Consequently, the set of real $t$ satisfying $\abs{a+tb'}<4^{-h}c_d$ is an open interval of length $2\cdot 4^{-h}c_d/\abs{b'}\le\frac{8}{3}\cdot 4^{-h}$. Because the grid spacing is $1/(2G)$, this interval contains at most $2G(\frac{8}{3}\cdot 4^{-h})+1$ grid points, a fraction at most $\frac{16}{3}\cdot 4^{-h}+1/G<6\cdot 4^{-h}+1/G$. Summing over $h$, the average multiplier of $w$ is bounded by
\[
 1 + 1 + \sum_{h=1}^{K_0-1} 2^h\left(6\cdot 4^{-h}+\frac{1}{G}\right)
 < 2 + 6\sum_{h=1}^\infty 2^{-h} + \frac{2^{K_0}}{G} = 2 + 6 + \frac{1}{2} < 16.
\]
By linearity of expectation, the average total charge is strictly less than $16W$. Choose the smallest index $j\in\{0,\dots,G-1\}$ whose total charge is at most $16W$, output $l+t_j r$, and let each pair's charge become its new weight $w'$.

Because the thresholds $4^{-h}c_d$ decrease strictly with $h$, the active indicators in~\eqref{eq:charge} for a pair form an initial segment $0,1,\dots,j'-1$ of some length $j'\in\{0,\dots,K_0\}$. We cannot have $j'=K_0$. Since $w\ge 1$ inductively, $j'=K_0$ would make $w'=w(1+\sum_{h=0}^{K_0-1}2^h)=w2^{K_0}>16W$, contradicting total charge at most $16W$. Hence $j'\le K_0-1$, so the updated weight is $w'=w(1+\sum_{h=0}^{j'-1}2^h)=2^{j'}w$, and the failure of indicator $h=j'$ yields
\[
 \abs{a+t_j b'} \ge 4^{-j'} c_d = c_d\left(\frac{w}{w'}\right)^2.
\]
In particular, $\abs{a+t_j b'}>0$, preserving the invariant $c_d>0$ at the next level.

Multiplying the ratio $\abs{d^T v_{\mathrm{parent}}}/\abs{d^T v_{\mathrm{child}}}\ge (w_{\mathrm{child}}/w_{\mathrm{parent}})^2$ along the path from the designated leaf of $\{p,q\}$ to the final output $x$ telescopes to
\[
 \abs{x_p-x_q} = \abs{d^T x} \ge \frac{\eta}{32 n B^2}\cdot\frac{1}{w_{\mathrm{final}}^2}.
\]
Each of the $\lceil\log_2 n\rceil+1$ levels multiplies the total weight by at most $16$, so every individual weight obeys $w_{\mathrm{final}}\le W_{\mathrm{final}}\le \binom{k}{2}16^{\lceil\log_2 n\rceil+1}<D$, yielding $\abs{x_p-x_q}\ge\delta$.

For the norm bound, because every join forms $l+tr$ with $t\in[1/2,1)$, the final point has the form $x=z+\sum_{i=1}^n \beta_i v_i$ with $\beta_i\in(0,1)$ for all $i$. By the triangle inequality, $\norm{x-z}_{H(z)}\le\sum_{i=1}^n\norm{v_i}_{H(z)}\le\eta$. Since every relative slack change obeys $\abs{a_i^T(x-z)}/s_i(z)\le\norm{x-z}_{H(z)}\le\eta<1$, the point $x$ is strictly feasible ($x\in\intr(K)$).

\emph{Implementation.} For one pair and threshold $h$, the grid
indices satisfying the strict inequality in \eqref{eq:charge} form an
integer interval. If $b'=0$ this is the whole grid or the empty set.
Otherwise solve for the two real roots of
$a+(G+j)b'/(2G)=\pm4^{-h}c_d$ and put them in increasing order
$r_-<r_+$. Use the half-open interval $[\mathrm{lo},\mathrm{hi})$ with
\[
 \mathrm{lo}=[\lfloor r_-\rfloor+1]_0^G,\qquad
 \mathrm{hi}=[\lceil r_+\rceil]_0^G,\qquad
 [s]_0^G=\min\{G,\max\{0,s\}\}.
\]
Binary search on $\{0,\ldots,G\}$ finds the first index greater than
$r_-$ and the first at least $r_+$, returning $G$ when no index qualifies.
This handles equality at either root without a floor operation.
Discard empty intervals. For each remaining interval, add $2^h w$ at
its start and subtract it at its end.

Sort the events, including a zero event at index zero. Start at charge
$W$ and apply all changes at the same index together before testing the
charge there. Between event indices the charge is constant, so this
finds the first acceptable grid point. Each pair occurs at most once
per level and $K_0=O(\log D)=O(\log n)$. Thus $O(n^2\log^2 n)$ intervals
suffice. Binary searches and comparison sorting cost $O(n^2\log^3 n)$
operations in total, including recomputation of the weights. The $n$
vector joins cost $O(n^2)$.
\end{proof}

\section{The gain from one additional row}\label{sec:progress}

The new row need not remove the center, or even the query point.
We choose its slack so that it has appreciable weight in the local
metric. Throughout, a barrier is attached to a list of rows, including
redundant rows. Identical feasible sets with different lists may have
different potentials.

Let $z\in\intr(K)$ be a certified center with metric $H=H(z)$, let $x\in\intr(K)$ be the separated query point of \cref{prop:sep} with margin $\delta$, and suppose the prefix batch of \cref{sec:round} produces $S>0$ and the short rational cut vector $b$ of \cref{lem:cut}. Define $\sigma\coloneqq\norm{b}_{H^{-1}}=(b^T H^{-1} b)^{1/2}$.

\begin{lemma}[Normalized cut width and dyadic offset]\label{lem:offset}
We have
\begin{equation}\label{eq:sigma}
 \frac{\delta}{3(B+\eta)} \le \sigma \le 1.
\end{equation}
Let $J$ be the smallest power of two at least $16(B+1)/\delta$, let $j\in\{0,\dots,4J\}$ be the least integer satisfying $(j/J)^2\ge 16\sigma^2$ (found by binary search), and set $u\coloneqq j/J$. Inserting the single linear inequality
\begin{equation}\label{eq:insert}
 b^T y \le \rho\coloneqq b^T z + u,
\end{equation}
we have $r\coloneqq \sigma/u\in[1/5,1/4]$, $\rho\ge\delta/3$, $\rho/u\ge 1-\eta r$, and $\rho\le 6$. Moreover, $K_+\coloneqq K\cap\{y:b^Ty\le\rho\}$ preserves invariants~\ref{inv:origin}--\ref{inv:min}, and $z$ remains strictly feasible for $K_+$ with new slack $u$.
\end{lemma}

\begin{proof}
Because $H\succeq 2I$ and $\norm{b}_1\le 1$, we have $\sigma^2=b^TH^{-1}b\le\frac{1}{2}\norm{b}_2^2\le\frac{1}{2}<1$. Conversely, by~\eqref{eq:cut},~\eqref{eq:outer}, and $\norm{x-z}_H\le\eta$,
\[
 \frac{\delta}{3}\le b^T x = b^T(x-z)+b^T(z-0)
 \le \sigma\big(\norm{x-z}_H+\norm{z}_H\big)\le\sigma(\eta+B),
\]
proving~\eqref{eq:sigma}. By choice of $J$, the grid step satisfies $1/J\le\delta/(16(B+1))<\sigma$. Since $4\sigma\le 4$, the binary search on $\{0,\dots,4J\}$ finds $u=j/J\in[4\sigma,4\sigma+1/J)\subseteq[4\sigma,5\sigma]$, so $r=\sigma/u\in[1/5,1/4]$.

Next, $b^Tz=b^Tx-b^T(x-z)\ge\delta/3-\eta\sigma$, whence $\rho=b^Tz+u\ge\delta/3+(4-\eta)\sigma>\delta/3$ and $\rho/u=1+(b^Tz)/u\ge 1-\eta\sigma/u=1-\eta r$. Since $z\in(-1,1)^n$ and $\norm{b}_1\le 1$, we have $\abs{b^Tz}<1$, so $\rho<1+5\sigma\le 6$. For every minimizer $S_*$, \eqref{eq:cut} gives $b^T\chi_*\le\delta/32<\delta/3\le\rho$, and $b^T 0=0<\rho$, preserving~\ref{inv:origin}--\ref{inv:min}.
\end{proof}

Subscripts $+$ denote quantities associated with the updated polytope $K_+$ (which has $m'=m+1$ rows). We show that inserting~\eqref{eq:insert} increases the minimum of the hybrid barrier by at least $1/1024$.

For any $y\in\intr(K)$, set $v\coloneqq y-z$, $p\coloneqq A(z)v$, $t\coloneqq\norm{p}_2=\norm{y-z}_H$, and $q\coloneqq\max(0,\max_{1\le i\le m}p_i)\in[0,1)$. Define the auxiliary scalar functions
\[
 \phi(s)\coloneqq -\log(1-s)-s\quad(s<1),\qquad L(t)\coloneqq t-\log(1+t)\quad(t\ge 0).
\]

The scalar $t$ measures total movement, whereas $q$ measures the
largest fractional decrease of an old slack. A large $q$ can suppress
the determinant gain from the new row. The next estimate keeps the
cubic and quartic terms from precisely that slack to compensate.

\begin{lemma}[Lower bound on the old barrier]\label{lem:oldbar}
For every $y\in\intr(K)$ at a certified center $z$,
\begin{equation}\label{eq:oldbar}
 \Psi(y)-\Psi(z)\ge -\tau t+\lambda\sum_{i=1}^m \phi(p_i)
\end{equation}
and
\begin{equation}\label{eq:phisum}
 \sum_{i=1}^m \phi(p_i) \ge L(t)+\frac{q^3}{3}+\frac{q^4}{4}.
\end{equation}
\end{lemma}

\begin{proof}
Write $\Psi=\Psi_1+\Psi_2$ as in the proof of \cref{lem:hessian}. Convexity of $\Psi_1$ gives $\Psi_1(y)-\Psi_1(z)\ge\nabla\Psi_1(z)^T v$. For the log-slack part, $s_i(y)/s_i(z)=1-p_i$ yields the exact identity
\[
 \Psi_2(y)-\Psi_2(z)=-\lambda\sum_{i=1}^m\log(1-p_i)
 =\lambda\sum_{i=1}^m p_i+\lambda\sum_{i=1}^m\phi(p_i)
 =\nabla\Psi_2(z)^T v+\lambda\sum_{i=1}^m\phi(p_i).
\]
Adding these relations and bounding $\nabla\Psi(z)^T v\ge -\norm{\nabla\Psi(z)}_{H^{-1}}\norm{v}_H\ge -\tau t$ proves~\eqref{eq:oldbar}.

For~\eqref{eq:phisum}, observe that for $a\ge 0$, $L'(a)=a/(1+a)$ gives the integral representation
\[
 \phi(-a)=L(a)=\int_0^a\frac{x}{1+x}\,dx = a^2\int_0^1\frac{s}{1+as}\,ds.
\]
If $p_i\le 0$, then $a=-p_i\in[0,t]$, so $\phi(p_i)\ge p_i^2\int_0^1\frac{s}{1+ts}\,ds$. If $0\le p_i<1$, expanding the Maclaurin series $\phi(p_i)=\sum_{r=2}^\infty p_i^r/r$ gives $\phi(p_i)\ge\frac{1}{2}p_i^2+\frac{1}{3}p_i^3+\frac{1}{4}p_i^4\ge p_i^2\int_0^1\frac{s}{1+ts}\,ds+\frac{1}{3}p_i^3+\frac{1}{4}p_i^4$, since $\frac{1}{2}=\int_0^1 s\,ds$. Summing over $i=1,\dots,m$, using $\sum_{i=1}^m p_i^2=t^2$, and retaining the cubic and quartic surplus at an index achieving $q$ (when $q>0$, or trivially when $q=0$) yields~\eqref{eq:phisum}, including at $t=0$.
\end{proof}

\begin{lemma}[Contribution of the new row]\label{lem:newrow}
Let $s_+(y)\coloneqq\rho-b^Ty$ be the slack of the new constraint~\eqref{eq:insert}. For every $y\in\intr(K_+)$,
\begin{equation}\label{eq:newrow}
 \Psi_+(y)-\Psi(y)
 = \frac{1}{2}\log\!\left(1+\frac{b^T H(y)^{-1} b}{s_+(y)^2}\right)+\lambda\log\frac{\rho}{s_+(y)}
 \ge \frac{1}{2}\log\!\left(1+\frac{r^2(1-q)^2}{(1+rt)^2}\right)-\lambda r t-2\lambda\eta r.
\end{equation}
\end{lemma}

\begin{proof}
Since $H_+(y)=H(y)+\frac{1}{s_+(y)^2}bb^T$, conjugating by $H(y)^{-1/2}$ transforms $H_+(y)$ into $I+\tilde b\tilde b^T$ with $\tilde b=s_+(y)^{-1}H(y)^{-1/2}b$, whose determinant is $1+\norm{\tilde b}_2^2=1+b^TH(y)^{-1}b/s_+(y)^2$. This establishes the identity in~\eqref{eq:newrow}.

For every old row $1\le i\le m$, $s_i(y)=(1-p_i)s_i(z)\ge(1-q)s_i(z)$, whence $H(y)\preceq(1-q)^{-2}H(z)$ and therefore $b^TH(y)^{-1}b\ge(1-q)^2 b^TH(z)^{-1}b=(1-q)^2\sigma^2$. Meanwhile, Cauchy--Schwarz gives $s_+(y)=u-b^Tv\le u+\sigma t=u(1+rt)$. Thus
\[
 \frac{b^TH(y)^{-1}b}{s_+(y)^2}\ge\frac{\sigma^2(1-q)^2}{u^2(1+rt)^2}=\frac{r^2(1-q)^2}{(1+rt)^2}.
\]
For the logarithmic term, \cref{lem:offset} gives $\rho/u\ge 1-\eta r$, so
\[
 \log\frac{\rho}{s_+(y)}=\log\frac{\rho}{u}-\log\frac{s_+(y)}{u}\ge\log(1-\eta r)-\log(1+rt)\ge -2\eta r-rt,
\]
using $\log(1-x)\ge -2x$ for $x\in[0,1/2]$ (here $\eta r\le 2^{-18}$) and $\log(1+x)\le x$ for $x\ge 0$.
\end{proof}

\begin{proposition}[Constant barrier potential progress]\label{prop:progress}
After inserting the row~\eqref{eq:insert} at a certified center $z$, the minimum $\Phi_+$ of $\Psi_+$ over $\intr(K_+)$ satisfies
\begin{equation}\label{eq:progress}
 \Phi_+ \ge \Psi(z) + \frac{1}{1024} \ge \Phi + \frac{1}{1024}.
\end{equation}
\end{proposition}

\begin{proof}
Combining~\eqref{eq:oldbar},~\eqref{eq:phisum}, and~\eqref{eq:newrow}, and using $r\le 1/4$ in the linear terms $-\lambda rt\ge -\frac{\lambda}{4}t$ and $-2\lambda\eta r\ge -\lambda\eta/2$, every $y\in\intr(K_+)$ satisfies
\begin{equation}\label{eq:comb}
 \Psi_+(y)-\Psi(z)
 \ge \lambda\!\left(\frac{3}{4}t-\log(1+t)+\frac{q^3}{3}+\frac{q^4}{4}\right)
 -\tau t-\frac{\lambda\eta}{2}
 +\frac{1}{2}\log\!\left(1+\left(\frac{r(1-q)}{1+rt}\right)^2\right).
\end{equation}
We verify that the right-hand side of~\eqref{eq:comb} is at least $1/1024$ in three cases. We use $\log 2<7/10$ and $\log(4/3)<288/1000$, both obtained by bounding $e^x$ below by $\sum_{k=0}^4 x^k/k!$ at the indicated arguments.
\begin{itemize}[leftmargin=1.8em]
\item \emph{Case 1. $t\ge 1$.} Differentiating $g_1(t)=\lambda(\frac{3}{4}t-\log(1+t))-\tau t$ gives $g_1'(t)=\lambda(\frac{3}{4}-\frac{1}{1+t})-\tau\ge\frac{\lambda}{4}-\tau>0$ for $t\ge 1$. Dropping the nonnegative $q$-powers and log-determinant term, the right-hand side of~\eqref{eq:comb} is at least
\[
 g_1(1)-\frac{\lambda\eta}{2}
 > \lambda\left(\frac{3}{4}-\frac{7}{10}\right)-\tau-\frac{\lambda\eta}{2}
 = \frac{1}{320}-2^{-16}-2^{-21}>\frac{1}{1024}.
\]
\item \emph{Case 2. $0\le t\le 1$ and $q\ge 1/2$.} On $t\ge 0$, the function $\frac{3}{4}t-\log(1+t)$ attains its unique minimum at $t=1/3$, where $\frac{1}{4}-\log(4/3)>-38/1000$. Since $q\ge 1/2$, we have $q^3/3+q^4/4\ge 1/24+1/64$, and dropping the nonnegative final logarithm gives
\[
 \Psi_+(y)-\Psi(z)
 > \lambda\left(-\frac{38}{1000}+\frac{1}{24}+\frac{1}{64}\right)-\tau-\frac{\lambda\eta}{2}
 > \frac{1}{1024}.
\]
\item \emph{Case 3. $0\le t\le 1$ and $0\le q\le 1/2$.}
Here $(1-q)/(1/r+t)\ge(1/2)/(5+1)=1/12$.
Using $\log(1+s)\ge s/(1+s)$ at $s=1/144$ bounds the last term
from below by $1/290$. Thus
\[
 \Psi_+(y)-\Psi(z)
 > \frac{1}{290}-\frac{38\lambda}{1000}-\tau-\frac{\lambda\eta}{2}
 > \frac{1}{1024}.
\]
\end{itemize}
Taking the infimum over all $y\in\intr(K_+)$ establishes~\eqref{eq:progress}.
\end{proof}

\section{Recentering on a rational grid}\label{sec:recenter}

To restore certification~\eqref{eq:cert} on the updated body $K_+$ without logarithms, roots, or oracle evaluations, we initialize at the old certified center $z\in\intr(K_+)$ and run a bounded number of dyadic-rounded local gradient steps. Let $m'\coloneqq m+1$ and let $\rho_{\min}\coloneqq\min_{1\le i\le m'}\rho_i$ be the smallest right-hand side of $K_+$.

\begin{lemma}[Sublevel-set localization and slack lower bound]\label{lem:sublevel}
For every point $y\in\intr(K_+)$,
\begin{equation}\label{eq:sublevel}
 \Psi_+(y)-\Psi_+(z)
 \ge -\tau t+\lambda\sum_{i=1}^m\phi(p_i)-\frac{1}{32}-\lambda r t
 \ge \lambda\left[\left(\frac{3}{4}-\frac{\tau}{\lambda}\right)t-\log(1+t)-\frac{1}{2}\right].
\end{equation}
Consequently, the initial barrier gap obeys $\Psi_+(z)-\Phi_+<\lambda=1/16$, and every point $y$ in the sublevel set $\{y\in\intr(K_+):\Psi_+(y)\le\Psi_+(z)\}$ satisfies $t=\norm{y-z}_{H(z)}<3$ and has every slack bounded below by
\begin{equation}\label{eq:smin}
 s_{\min}\coloneqq \frac{\rho_{\min}}{32(1+B)}.
\end{equation}
\end{lemma}

\begin{proof}
At $z$, the rank-one determinant increment equals $\frac{1}{2}\log(1+r^2)\le\frac{1}{2}r^2\le\frac{1}{32}=\frac{\lambda}{2}$, while at $y$ the corresponding increment is nonnegative. Subtracting the identity in~\eqref{eq:newrow} at $z$ from that at $y$ cancels $\rho$ and gives
\[
 (\Psi_+(y)-\Psi(y))-(\Psi_+(z)-\Psi(z))
 \ge -\frac{1}{32}+\lambda\log\frac{u}{s_+(y)}
 \ge -\frac{1}{32}-\lambda r t,
\]
since $s_+(y)\le u(1+rt)$ implies $\log(u/s_+(y))\ge -\log(1+rt)\ge -rt$. Adding~\eqref{eq:oldbar} yields the first inequality in~\eqref{eq:sublevel}, and applying~\eqref{eq:phisum} together with $r\le 1/4$ yields the second.

By concavity of $t\mapsto\log(1+t)$, its tangent line at $t=1$ gives $\log(1+t)\le\frac{1}{2}t+\log 2-\frac{1}{2}<\frac{1}{2}t+\frac{1}{2}$ for all $t\ge 0$ (since $\log 2<7/10<1$). Hence the bracketed expression in~\eqref{eq:sublevel} satisfies
\[
 \left(\frac{3}{4}-\frac{\tau}{\lambda}\right)t-\log(1+t)-\frac{1}{2}
 \ge \left(\frac{1}{4}-\frac{\tau}{\lambda}\right)t-\log 2
 > \left(\frac{1}{4}-\frac{\tau}{\lambda}\right)t-1 \ge -1
\]
for all $t\ge 0$ (using $\frac{1}{4}-\frac{\tau}{\lambda}>0$). Multiplying by $\lambda=1/16$ yields $\Psi_+(y)-\Psi_+(z)>-1/16$ everywhere on $\intr(K_+)$, so $\Psi_+(z)-\Phi_+<1/16$.

At $t=3$, since $\log 4=2\log 2<14/10$, we have $3(\frac{3}{4}-\frac{\tau}{\lambda})-\log 4-\frac{1}{2}>0$, and for $t\ge 3$ the derivative $(\frac{3}{4}-\frac{\tau}{\lambda})-\frac{1}{1+t}\ge\frac{1}{2}-\frac{\tau}{\lambda}>0$. Hence the right-hand side of~\eqref{eq:sublevel} is strictly positive for all $t\ge 3$. Therefore every $y$ with $\Psi_+(y)\le\Psi_+(z)$ has $t<3$.

Substituting $\Psi_+(y)\le\Psi_+(z)$ and $t<3$ into the first inequality of~\eqref{eq:sublevel} and dividing by $\lambda$ gives
\[
 \sum_{i=1}^m\phi(p_i) < \frac{3\tau}{\lambda}+\frac{1}{2}+\frac{3}{4} < 2.
\]
Each term $\phi(p_i)\ge 0$, so $-\log(1-p_i)=\phi(p_i)+p_i<2+1=3$, giving $1-p_i>e^{-3}>1/32$. By \cref{lem:outer}, every old slack at $y$ satisfies $s_i(y)=(1-p_i)s_i(z)>\frac{\rho_i}{32(1+B)}\ge s_{\min}$. For the new row, $t<3$ yields $s_+(y)=u-b^Tv\ge u(1-rt)>u/4$, while $\rho=b^Tz+u\le B\sigma+u\le(1+B)u$ by~\eqref{eq:outer}, so $s_+(y)>\frac{\rho}{4(1+B)}>s_{\min}$.
\end{proof}

\paragraph{Bounded-step rational descent.}
Set the center grid denominator $N$ to be the least power of two satisfying
\[
 N \ge \frac{2^{16}(1+B)(m')^2}{\tau\rho_{\min}}.
\]
Starting from $y^{(0)}=z$, at iterate $y\in\intr(K_+)$ let $M\coloneqq H_+(y)$, $g\coloneqq\nabla\Psi_+(y)$, and $a\coloneqq\norm{g}_{M^{-1}}=(g^TM^{-1}g)^{1/2}$. If $a^2\le\tau^2$, halt and return $y$. Otherwise, let $U$ be the smallest power of two satisfying $U\ge\max(1,a)$, testing $U^2\ge a^2$ by doubling from one. We have $a^2=(\ell+\lambda\one)^T\Pi_+(\ell+\lambda\one)\le(1+\lambda)^2 m'$ since $\Pi_+$ is a projection, so $U=O(\sqrt{m'})$. Define the unrounded local gradient step
\[
 d\coloneqq -\frac{1}{16 U} M^{-1}g,\qquad d_0\coloneqq \norm{d}_M = \frac{a}{16 U},
\]
and obtain the next iterate $y^{\mathrm{next}}=y+d+e$ by rounding each coordinate of $y+d$ down to the nearest integer multiple of $1/N$.

\begin{proposition}[Rational recentering in $O(1)$ steps]\label{prop:recenter}
Starting at the stored dyadic center $z$, every iterate of bounded-step rational descent stays strictly feasible in the sublevel set $\{y:\Psi_+(y)\le\Psi_+(z)\}$, and every non-halting step decreases $\Psi_+$ by at least $\tau^2/64$. Consequently, the procedure takes strictly fewer than $4/\tau^2$ non-halting steps and terminates with a certified dyadic center for $K_+$ in fewer than $4/\tau^2+1$ iterations, using zero oracle queries, logarithms, or square roots.
\end{proposition}

\begin{proof}
Induct on the iteration index, assuming $y$ is in the sublevel set and satisfies $a>\tau$. If $a\le 1$, then $U=1$ and $d_0=a/16\in(\tau/16,1/16]$. If $a>1$, then $U<2a$ and $d_0=a/(16U)\in(1/32,1/16]$. In both cases, $\tau/32\le d_0\le 1/16$ and $d_0\le a/16$.

Since every coordinate of the rounding error $e$ satisfies $\abs{e_r}<1/N$ and every row of $K_+$ obeys $\norm{a_i}_1\le 1$, \cref{lem:sublevel} gives $\abs{a_i^T e}/s_i(y)\le 1/(Ns_{\min})$ for all $1\le i\le m'$. Therefore
\[
 \norm{e}_M \le \frac{\sqrt{m'}}{N s_{\min}}
 = \frac{32(1+B)\sqrt{m'}}{N\rho_{\min}}
 \le \frac{32\tau}{2^{16}(m')^{3/2}}
 < \frac{\tau}{512} \le \frac{d_0}{16}.
\]
Along the segment $y(\theta)=y+\theta(d+e)$ ($\theta\in[0,1]$), we have $\norm{\theta(d+e)}_M\le\frac{17}{16}d_0\le\frac{17}{256}<\frac{1}{8}$. Thus every relative slack change along the segment is strictly less than $1/8$, keeping the entire segment strictly feasible in $\intr(K_+)$ with every slack at least $7/8$ of its value at $y$. It follows that $H_+(y(\theta))\preceq(8/7)^2 M$, so~\eqref{eq:hess} yields
\[
 \nabla^2\Psi_+(y(\theta)) \preceq (5+\lambda)\left(\frac{8}{7}\right)^2 M = \frac{324}{49}M \preceq 8M.
\]
By Taylor's theorem with integral remainder, using $g^T d=-a d_0$, $g^T e\le a\norm{e}_M\le a d_0/16$, and $d_0^2\le a d_0/16$,
\[
 \Psi_+(y+d+e)-\Psi_+(y)
 \le -a d_0 + \frac{a d_0}{16} + 4\left(\frac{17}{16}d_0\right)^2
 \le a d_0\left(-\frac{15}{16}+\frac{289}{1024}\right)
 \le -\frac{1}{2}a d_0
 \le -\frac{\tau^2}{64}.
\]
This preserves membership in the sublevel set and proves by induction that the number of non-halting steps $N_{\mathrm{steps}}$ satisfies
\[
 N_{\mathrm{steps}} \le \frac{\Psi_+(z)-\Phi_+}{\tau^2/64} < \frac{1/16}{\tau^2/64} = \frac{4}{\tau^2}
.\]
\end{proof}

The step bound is an absolute constant, but $4/\tau^2=2^{34}$ is
large. Its role is to bound the worst-case cost of a simple fallback.
\Cref{sec:shortcut} gives a rational acceptance test for faster proposals.

\section{Termination and recovery of all minimizers}\label{sec:term}

\paragraph{Complete execution order.}
\begin{enumerate}[leftmargin=2em,itemsep=0.25em]
\item If $n=0$, query $\varnothing$ in one batch and return $f(\varnothing)$, $\varnothing$, and the empty rule set. Otherwise initialize $K=[-1,1]^n$, $z=0$, and singleton blocks $\mathcal{B}=\{\{i\}:i\in V\}$.
\item At the certified center $z\in\intr(K)$, compute $H(z)^{-1}$ and perform the agreement merges~\eqref{eq:merge}.
\item If $k=\abs{\mathcal{B}}=1$, query $\varnothing$ and $V$ in one batch, set $S=0$ and $c=\min\{f(\varnothing),f(V)\}$, and jump to Step~5. Otherwise run the weighted binary-tree separation of \cref{prop:sep} to obtain $x\in\intr(K)$ with pairwise representative gaps at least $\delta$, and sort the $k$ blocks by decreasing representative coordinate of $x$.
\item Query all $k+1$ prefixes $P_0,\dots,P_k$ in one parallel batch and compute $c$, $h_j$, and $S=\sum_{j=1}^{k-1}h_j$. If $S=0$, proceed to Step~5. Otherwise form the short cut $b$ (\cref{lem:cut}), insert~\eqref{eq:insert} (\cref{lem:offset}), restore certification~\eqref{eq:cert} via \cref{prop:recenter}, and return to Step~2.
\item Keep the first $P_j$ with $F(P_j)=c$. Run the decoder below
and return $c$, the union of the blocks in $P_j$, and the decoded rules.
\end{enumerate}

\begin{theorem}[Round and query bound for the localization phase]\label{thm:rounds}
For $n\ge 2$, the localization loop performs $k'=O(n\log(n+2))$ cut insertions before terminating with $S=0$. Consequently, it uses $k'+1=O(n\log(n+2))$ adaptive oracle rounds, width at most $n+1$, and $O(n^2\log(n+2))$ value queries.
\end{theorem}

\begin{proof}
Consider any prefix of the run containing $k'$ insertions, so the polytope has $m=2n+k'$ rows. Because $\delta(n,m)$ in~\eqref{eq:delta} is decreasing in $m$, every row inserted so far (whether by \cref{lem:offset} with $\rho\ge\delta/3$, or by an optional certified shortcut of \cref{sec:shortcut} with $\rho\ge\delta/4$) and every cube row (with $\rho=1$) satisfies $\rho_i\ge\delta(n,m)/4$.

At the origin $y=0$, every slack equals $\rho_i$, so all normalized logarithmic terms in~\eqref{eq:barrier} vanish and $\Psi(0)=\frac{1}{2}\log\det H(0)$. Since $\norm{a_i}_2^2\le\norm{a_i}_1^2\le 1$, we have $\tr H(0)=\sum_{i=1}^m\norm{a_i}_2^2/\rho_i^2\le 16m/\delta(n,m)^2$. By the arithmetic--geometric mean inequality applied to the $n$ positive eigenvalues of $H(0)$, $\det H(0)\le(\tr H(0)/n)^n$. Meanwhile, the initial cube satisfies $\Phi_0=\Psi_0(0)=\frac{n}{2}\log 2$, and every insertion increases $\Phi$ by at least $1/1024$ by \cref{prop:progress} (or \cref{prop:shortcut} for a certified shortcut). Therefore
\begin{equation}\label{eq:potential}
 \frac{n}{2}\log 2 + \frac{k'}{1024}
 \le \Phi \le \Psi(0)
 \le \frac{n}{2}\log\!\left(\frac{16m}{n\,\delta(n,m)^2}\right).
\end{equation}
From~\eqref{eq:delta}, $B=64m$, and $D\le 256 n^6$, we have $1/\delta(n,m)=O(n^{13}m^2)$, so $16m/(n\delta(n,m)^2)\le C_0 n^{25}m^5$ for an absolute constant $C_0$. Dividing~\eqref{eq:potential} by $n$ and setting $u'\coloneqq k'/n$ (so $m=n(2+u')$) yields
\[
 u' \le C'\big[\log(n+2)+\log(3+u')\big]
\]
for an absolute constant $C'>0$. Because $v\mapsto\log(3+v)-v/(2C')$ is bounded above on $[0,\infty)$ by a constant depending only on $C'$ (as seen by differentiating), we obtain $u'/2\le C'\log(n+2)+O(1)$, i.e., $k'=O(n\log(n+2))$. Since each insertion consumes one batch and termination consumes one final batch, the localization phase uses $k'+1=O(n\log(n+2))$ batches of width at most $n+1$.
\end{proof}

\subsection{The downward sweep}\label{sec:decode}

The chain gives a zero greedy base of $h$. Its tight sets have the
classical partial order of Bixby, Cunningham and Topkis~\cite{BCT85}.
To use their nondecreasing rank convention, add a sufficiently large
multiple of cardinality to $h$ and the corresponding constant vector
to the base. This preserves tightness and is only an interpretation.
The sweep below asks all tests for the same earlier block in parallel.

Relabel the $k$ terminal blocks as $1,2,\dots,k$ in the order of the terminal chain $P_0\subset P_1\subset\dots\subset P_k$, where $P_j=\{1,\dots,j\}$. Because $S=0$, \cref{lem:greedy} ensures $h\ge 0$ everywhere on $2^{\{1,\dots,k\}}$ and $h(P_j)=0$ for every $0\le j\le k$. Let $\mathcal{Z}\coloneqq\{X\subseteq\{1,\dots,k\}:h(X)=0\}$ be the family of zero sets of $h$. By submodularity and nonnegativity of $h$, if $X,Y\in\mathcal{Z}$ then $0\le h(X\cup Y)+h(X\cap Y)\le h(X)+h(Y)=0$, so $\mathcal{Z}$ is a ring family (closed under union and intersection) containing $\varnothing$ and $\{1,\dots,k\}$. For each $i\in\{1,\dots,k\}$, the unique smallest zero set containing $i$ is
\[
 D_i \coloneqq \bigcap\{X\in\mathcal{Z} : i\in X\}.
\]
Since $P_i\in\mathcal{Z}$ contains $i$, the set $D_i$ belongs to $\mathcal{Z}$ and satisfies $i\in D_i\subseteq P_i=\{1,\dots,i\}$.

\paragraph{Decoder.}
Initialize $R_i\coloneqq\{i\}$ for each $1\le i\le k$. For $j=k-1,k-2,\dots,1$ (in decreasing order), issue one parallel batch of size $k-j\le k-1$ querying
\[
 F(P_{j-1}\cup R_i)\qquad\text{for all } i\in\{j+1,\dots,k\}.
\]
For each $i>j$, insert $j$ into $R_i$ if and only if $F(P_{j-1}\cup R_i)>c$. After the loop $R_i=D_i$ as proved below. The two original endpoint values determine the remaining constraints.
\begin{itemize}[leftmargin=1.8em]
\item if $F(\varnothing)>c$, impose the forced-in constraint $1\in X$.
\item if $F(P_k)>c$, impose the forced-out constraint $k\notin X$.
\end{itemize}
Finally, expand every block $C_r\subseteq V$ back to the ground set $V$. Use the forced-in set $L\coloneqq C_1$ if $F(\varnothing)>c$ (else $\varnothing$), set the allowed set $U\coloneqq V\setminus C_k$ if $F(P_k)>c$ (else $V$), and for each $u\in C_i$ record the implication set $\mathrm{Req}(u)\coloneqq\bigcup_{r\in D_i} C_r$ (encoding $u\in S\Rightarrow \mathrm{Req}(u)\subseteq S$).

\begin{proposition}[Exactness and complexity of the terminal Birkhoff decoder]\label{prop:decode}
The decoder uses exactly $k-1\le n-1$ additional adaptive rounds, batch width at most $k-1\le n-1$, and $\binom{k}{2}\le\binom{n}{2}$ additional value queries. A subset $S\subseteq V$ minimizes $f$ if and only if
\[
 L\subseteq S\subseteq U \qquad\text{and}\qquad \mathrm{Req}(u)\subseteq S \quad\text{for all } u\in S.
\]
\end{proposition}

\begin{proof}
We first prove by downward induction on $j=k-1,\dots,1$ that immediately before processing round $j$, every $i>j$ satisfies $R_i=D_i\cap\{j+1,\dots,k\}$. When $i$ first enters the active range (at $j=i-1$), $R_i=\{i\}=D_i\cap\{i,\dots,k\}$ because $i\in D_i\subseteq P_i$.

In round $j$, for each $i>j$, let $Q_{i,j}\coloneqq P_{j-1}\cup R_i$. Since $i\in R_i$ while $j\notin P_{j-1}$ and $j\notin R_i\subseteq\{j+1,\dots,k\}$, the block subset $Q_{i,j}$ is proper and nonempty, so $h(Q_{i,j})=F(Q_{i,j})-c$.
\begin{itemize}[leftmargin=1.8em]
\item If $j\notin D_i$, then $D_i\subseteq\{1,\dots,i\}\setminus\{j\}$ implies $D_i\subseteq P_{j-1}\cup(D_i\cap\{j+1,\dots,k\})=Q_{i,j}$, so $Q_{i,j}=P_{j-1}\cup D_i$. Because both $P_{j-1}$ and $D_i$ lie in the ring $\mathcal{Z}$, we have $Q_{i,j}\in\mathcal{Z}$, hence $F(Q_{i,j})=c$ and $j$ is not added to $R_i$.
\item If $j\in D_i$, then $Q_{i,j}$ contains $i$ but omits $j$, so $Q_{i,j}$ cannot contain $D_i$. By minimality of $D_i$, $Q_{i,j}\notin\mathcal{Z}$, hence $h(Q_{i,j})>0$, i.e., $F(Q_{i,j})>c$, and $j$ is added to $R_i$.
\end{itemize}
Thus after round $j$, $R_i=D_i\cap\{j,\dots,k\}$ for all $i>j$. Upon termination, $R_i=D_i$ for all $i\in\{2,\dots,k\}$, while $R_1=\{1\}=D_1$ since $1\in D_1\subseteq P_1$. A set $X$ lies in $\mathcal Z$ precisely when $D_i\subseteq X$ for
each $i\in X$. Necessity follows from minimality, and sufficiency from
$X=\bigcup_{i\in X}D_i$ and closure under unions, including the empty union.

It remains to pass from $\mathcal{Z}$ to the true minimizers $\{X:F(X)=c\}$. For $k=1$, the two endpoint checks directly exclude $\varnothing$ if $F(\varnothing)>c$ and exclude $P_1$ if $F(P_1)>c$, and both cannot trigger since $c=\min\{F(\varnothing),F(P_1)\}$. For $k\ge 2$, every proper nonempty $X\subsetneq\{1,\dots,k\}$ satisfies $F(X)=c\iff X\in\mathcal{Z}$. Suppose $F(\varnothing)>c$. Then $\varnothing$ is not a minimizer of $F$. Every nonempty $X\in\mathcal{Z}$ must then contain $1$. Indeed, if $1\notin X$, both $X$ and $P_1=\{1\}$ are proper nonempty zero sets, so $F(X)=F(P_1)=c$. Since $X\cap P_1=\varnothing$, submodularity of $F$ gives
\[
 F(\varnothing)+F(X\cup P_1)\le F(X)+F(P_1)=2c,
\]
forcing $F(\varnothing)\le c$ because $F(X\cup P_1)\ge c$, a contradiction. Symmetrically, if $F(P_k)>c$, then $P_k$ does not minimize $F$, and every $X\in\mathcal{Z}\setminus\{P_k\}$ must omit $k$ (otherwise $X$ and $P_{k-1}$ are both proper nonempty minimizers with $X\cup P_{k-1}=P_k$, so submodularity forces $F(P_k)\le c$). Hence $X$ minimizes $F$ if and only if $X\in\mathcal{Z}$, $(F(\varnothing)>c\Rightarrow 1\in X)$, and $(F(P_k)>c\Rightarrow k\notin X)$.

Finally, by invariant~\ref{inv:min}, $S\subseteq V$ minimizes $f$ if and only if $S=\bigcup_{r\in X}C_r$ for a minimizer $X$ of $F$. Since $i\in D_i$ implies $C_i\subseteq\mathrm{Req}(u)$ for all $u\in C_i$, the condition $\mathrm{Req}(u)\subseteq S$ for all $u\in S$ automatically enforces that $S$ is a union of blocks $C_r$ indexed by a set $X\in\mathcal{Z}$, and the constraints $L\subseteq S\subseteq U$ enforce the exact endpoint conditions.
\end{proof}

Combining \cref{thm:rounds} and \cref{prop:decode} gives $O(n\log(n+2))+(k-1)=O(n\log(n+2))$ total adaptive rounds, maximum batch width $n+1$, and $O(n^2\log(n+2))+\binom{k}{2}=O(n^2\log(n+2))$ total value queries.

\section{Local work and encoding lengths}\label{sec:strong}

We give the implementation for \cref{thm:main} first. An optional
acceleration of the local computation is analyzed in \cref{sec:shortcut}.

\paragraph{Arithmetic model.}
All norm tests use squared norms. For example, the offset search tests
$j^2\ge16J^2 b^TH^{-1}b$. The searches for the powers of two in
\cref{lem:cut,prop:sep,lem:offset,prop:recenter} use doubling.
Integer searches on bounded intervals can test successive binary digits
starting with the most significant, using just arithmetic and comparisons.
In particular, $\|d\|_2\le\|d\|_M/\sqrt2$ and $y\in(-1,1)^n$, so the
floor of $N(y_i+d_i)$ can be found in $[-2N,2N]$ in $O(\log N)$
operations. No evaluation of a logarithm or a square root is needed.

\paragraph{Work.}
Each certification or descent step forms $H=A^TA$, inverts it, and
computes the leverage scores by taking row inner products of $AH^{-1}$
with $A$. This costs $O(mn^2+n^3)=O(mn^2)$ by dense algebra.
There are $O(1)$ such steps per insertion. Per batch we also spend
$O(n^2)$ on merging, sorting and writing prefixes, $O(n^2\log^3 n)$
on separation, and $O(n\log(n+m))$ on the cut weights.
Writing the decoder queries and expanding the implications costs
$O(n^3)$ in total. Since $m=O(n\log n)$, the total is
\[
 O\big(n\log n\,(n^3\log n+n^2\log^3 n)+n^3\big)=O(n^4\log^2 n).
\]

\paragraph{Stored state.}
The offset floor in the proof of \cref{thm:rounds} is inverse polynomial
in $n,m$. Thus $T,J,N$ have $O(\log(n+m))$ bits. The center grids are
nested, since the row count increases and $\rho_{\min}$ cannot increase.
This also covers a descent taking zero steps. Centers, row coefficients
and offsets are dyadic with $O(\log(n+m))$ bits per entry. In particular,
$b^Tz+u$ uses a common power-of-two denominator and is bounded by six.
This is the entire numerical state needed for the next iteration,
apart from any cached oracle replies.

\paragraph{Within a step.}
For a grid point $z$ and each row, take a single scale $2^{q_i}$ clearing
both the slack and the row, and write
\[
 p_i=2^{q_i}s_i(z)>0,\qquad c_i=2^{q_i}a_i,\qquad
 D_H=\prod_i p_i^2,\qquad
 \widetilde H=D_H H=\sum_i\Big(\prod_{j\ne i}p_j^2\Big)c_i c_i^T .
\]
The $p_i$ and entries of $c_i$ are integers of $O(\log(n+m))$ bits.
Consequently $\widetilde H$ is integral with $O(m\log(n+m))$ bits
per entry, and all minors have $O(nm\log(n+m))$ bits by Hadamard's
inequality. Positive definiteness permits elimination in the given
order. Intermediate Schur complements have entries that are ratios
of bordered minors to principal minors. The same bounds apply to the
augmented system with identity right-hand sides, or one may use
fraction-free elimination. In particular,
\[
 H^{-1}=D_H\,\operatorname{adj}(\widetilde H)/\det\widetilde H .
\]
The leverage scores, gradient, residual and direction require a fixed
number of matrix products and sums of polynomial size using these
entries. Even multiplying together the denominators in any one sum
gives polynomial bit length. Rounding resets the coordinates before
the next step. These are bounds on reduced rational representations,
independent of whether scales are explicitly formed.

In \cref{prop:sep} all columns start with a common denominator. A path
adds $O(\log n)$ dyadic factors of $O(\log n)$ bits each. Thus all
projections and interval endpoints have polynomial bit length. The
point is discarded after sorting. If replies have at most $\ell$ bits,
the quantities compared in \cref{lem:cut} use $O(n)$ replies and short
integer coefficients, hence $O(n\ell+\log(n+m))$ bits after common
denominators are taken. Only the rounded weights enter the geometric
state. This proves the arithmetic and bit bounds of \cref{thm:main}.

\begin{remark}[Fast products]\label{rem:fmm}
Let $\omega$ be the exponent over $\Q$ obtained by recursive bilinear
matrix multiplication. For fixed $\varepsilon>0$ choose a fixed rational
scheme with exponent $\omega'$ strictly between $2$ and
$\omega+\varepsilon/2$ (allowing slack in the exponent). Partition $A$
into $\lceil m/n\rceil$ row blocks and pad the last block. Forming $H$
and $AH^{-1}$ takes $O(m n^{\omega'-1})$ operations. Inversion takes
$O(n^{\omega'})$ by recursively inverting a leading half and its Schur
complement. Both remain positive definite. A nested Schur complement is
obtained by eliminating a single combined index set, and the inverse
of each such principal Schur block is a principal block of the inverse
on the combined indices. Thus the minor bounds apply at recursive
boundaries. Inside a product, the fixed rational linear combinations
have logarithmic recursion depth before and after the scalar products.
With common input denominators, clearing the fixed coefficients at
each level costs only $O(\log n)$ extra bits. This preserves polynomial
encoding lengths and gives $O(n^{\omega+1+\varepsilon})$ total work.
\end{remark}

\section{A rational test for optional shortcuts}\label{sec:shortcut}

A tentative offset may give a much faster local computation. We can
certify its gain without evaluating the minimum of either barrier.
For $y\in\intr(K)$ define the positive score
\[
 Q_K(y)\coloneqq (\det H(y))^8 \prod_{i=1}^m \frac{\rho_i}{s_i(y)},
\]
so that $\log Q_K(y)=16\Psi(y)$. For rational data and rational $y$
this score is rational.

\begin{lemma}[Certified optimality gap at any certified center]\label{lem:certgap}
At any certified center $w\in\intr(K)$, we have $0\le\Psi(w)-\Phi\le\tau^2/\lambda$.
\end{lemma}

\begin{proof}
Applying \cref{lem:oldbar} at $w$ yields $\Psi(y)-\Psi(w)\ge\lambda L(t)-\tau t$ for all $y\in\intr(K)$, where $t=\norm{y-w}_{H(w)}$. For $t\ge 1$, the derivative $\lambda\frac{t}{1+t}-\tau\ge\frac{\lambda}{2}-\tau>0$, so the minimum of the right-hand side occurs on $t\in[0,1]$. On $[0,1]$, the integral representation $L(t)=t^2\int_0^1\frac{s}{1+ts}\,ds\ge t^2\int_0^1\frac{s}{2}\,ds=\frac{t^2}{4}$ gives
\[
 \lambda L(t)-\tau t \ge \frac{\lambda}{4}t^2-\tau t
 = \frac{\lambda}{4}\left(t-\frac{2\tau}{\lambda}\right)^2-\frac{\tau^2}{\lambda}
 \ge -\frac{\tau^2}{\lambda}.
\]
Taking the infimum over $y\in\intr(K)$ gives $\Phi-\Psi(w)\ge -\tau^2/\lambda$.
\end{proof}

\begin{proposition}[Soundness of certified shortcut insertions]\label{prop:shortcut}
Let $b$ be the cut vector of \cref{lem:cut} at a certified center $z$ of $K$. Suppose we test any fixed number of candidate dyadic offsets $\rho\in[\delta/4,6]$ of bit length $O(\log(n+m))$, setting $K_+=K\cap\{y:b^Ty\le\rho\}$. Because $\delta/4>\delta/32$, every such $K_+$ preserves~\ref{inv:origin}--\ref{inv:min}. Accept a trial with a short dyadic point $w\in\intr(K_+)$ (rounded to the center grid of $K_+$) only if $w$ passes~\eqref{eq:cert} on $K_+$ and satisfies the rational inequality
\begin{equation}\label{eq:shortcut}
 32\,Q_{K_+}(w) \ge 33\,Q_K(z).
\end{equation}
Then $\Phi_+\ge\Phi+1/1024$, so the global bound~\eqref{eq:potential} remains valid. For the regular offset~\eqref{eq:insert}, any short dyadic point $w\in\intr(K_+)$ passing~\eqref{eq:cert} may be accepted immediately without checking~\eqref{eq:shortcut}, as~\eqref{eq:progress} already holds.
\end{proposition}

\begin{proof}
Taking logarithms in~\eqref{eq:shortcut}, dividing by $16$, and using $\log(1+1/32)\ge\frac{1/32}{33/32}=\frac{1}{33}$ gives $\Psi_+(w)-\Psi(z)\ge\frac{1}{528}$. Applying \cref{lem:certgap} at $w$ on $K_+$ yields
\[
 \Phi_+ \ge \Psi_+(w)-\frac{\tau^2}{\lambda}
 \ge \Psi(z)+\frac{1}{528}-\frac{\tau^2}{\lambda}
 \ge \Phi+\frac{1}{528}-\frac{\tau^2}{\lambda}
 > \Phi+\frac{1}{1024},
\]
since $\tau^2/\lambda=2^{-28}$. A rejected trial leaves $K$ and $z$ untouched. If all trials fail, the algorithm executes the regular insertion~\eqref{eq:insert} and bounded-step descent (\cref{prop:recenter}).
\end{proof}

\paragraph{Capped Newton proposals.}
For small exact runs the reference program tries offsets $2^{-14}$,
$2^{-6}$ and $2^{-24}$ when they lie in $[\delta/4,\rho_{\rm reg})$,
where $\rho_{\rm reg}$ is the regular offset. It starts at $z$ if
strictly feasible, and otherwise at zero. It tries at most $48$ rounded
Newton steps and at most $12$ step sizes per step by halving, retaining
only feasible points with smaller score. For the regular offset it
tries at most $12$ steps before reverting to bounded-step descent from
$z$. The tests in \cref{prop:shortcut} determine acceptance.

For clarity, the Newton trials also have polynomial bit complexity.
Use the notation of \cref{sec:strong} for the trial matrix. Since
$p_i p_j\mid D_H$ even when $i=j$, the projection entries
\[
 \Pi_{ij}=\frac{D_H}{p_i p_j\det\widetilde H}\,
              c_i^T\operatorname{adj}(\widetilde H)c_j
\]
have common denominator $\det\widetilde H$. By \cref{lem:hessian},
$16D_H(\det\widetilde H)^2$ clears the Hessian. Its scaled integer
entries have $O(nm\log(n+m))$ bits and its minors have
$O(n^2m\log(n+m))$ bits. The score also has polynomial bit length
by its product formula. To round trial steps, one may immediately
reject a coordinate outside $(-1,1)$ before flooring, since its
rounded point cannot be strictly feasible. Each retained iterate is
on the short grid. The full projection and Hessian cost
$O(m^2 n+mn^2)$ operations per trial with dense products. The fixed
trial caps therefore preserve $\Otil(n^4)$ total work, or
$O(n^{\omega+1+\varepsilon})$ with fast products on square blocks.

\section{How much does a chain of minimizers reveal?}\label{sec:output}

Consider the problem left after a terminal batch. We know the values on
a maximal chain in the Boolean lattice, and for the lowered function all
these values are zero. We first give a schedule that exploits extra
width. We then show that the quadratic number of queries is necessary
even when no endpoint correction is needed.

\subsection{A balanced schedule}

\begin{proposition}\label{prop:balanced}
Given the terminal prefix values on $k$ blocks, one can recover the family
with $\binom{k}{2}$ additional queries in at most $\lceil\log_2 k\rceil$
rounds. With a width cap $w\ge1$, at most
$\lceil\log_2 k\rceil+\lfloor\binom{k}{2}/w\rfloor$ rounds suffice.
\end{proposition}

\begin{proof}
Use the notation of \cref{sec:decode}. Write $i\to j$ when $j\in D_i$.
This relation is reflexive and transitive, and $i\to j$ implies $i\ge j$.
The zero sets of $h$ are exactly the sets closed under these implications.
In an interval $I=[a,b]$ of indices, a subset $X\subseteq I$ is closed
under the relation restricted to $I$ precisely when
$P_{a-1}\cup X$ is closed globally. Thus one value query tests closure
in any interval, using the stored values at the two endpoints if needed.

Bisect the ordered indices recursively into consecutive intervals of
sizes differing by at most one. Within a singleton the relation is known.
Suppose the relations in the left and right children $A,B$ of $I$
are known. For every $i\in B$ and $j\in A$ test the set
\[
 X_{ij}=\{u\in A:u\not\to j\}\ \cup\ \{v\in B:i\to v\}.
\]
The first part is the largest closed set in $A$ omitting $j$ and the
second is the smallest closed set in $B$ containing $i$. If $i\to j$,
the test fails. Conversely, a failed test must come from a crossing
implication $v\to u$ with $i\to v$ and $u\to j$, giving $i\to j$
by transitivity. Thus all crossing decisions use one batch.

Process disjoint intervals at the same tree height together. Every pair
is tested at its unique split. If a level contains $s$ tests, it needs
at most $1+s/w$ batches of width $w$. Summing and using integrality
gives the stated bound. Expanding sets and restoring the original
endpoints as in \cref{prop:decode} takes no further queries. Explicit
incidence vectors cost $O(nk^2)$ total local work including the tests.
\end{proof}

\subsection{A quadratic lower bound with a common optimal chain}

Harvey's proof~\cite[Theorem 5.11]{Harvey08} encodes a bipartite graph in
the zero sets of a directed cut. Counting possible answers loses a
logarithm. Instead we keep a single reference function and arrange for
each possible change in the answer to be visible at just one set.
Graur, Pollner, Ramaswamy and Weinberg~\cite[\S4]{GPRW} use single-set
changes for minimization over nonempty proper sets. Here both endpoints
stay optimal and the change affects only the family of minimizers.

\begin{theorem}[Full recovery]\label{thm:quadratic}
Put $p=\lfloor n^2/4\rfloor$. Even for submodular functions with values
in $\{0,1,2\}$ and a supplied maximal chain of zero-valued minimizers,
any algorithm recovering all minimizers with error at most $\epsilon$
on each input makes at least $(1-\epsilon)p-\epsilon$ further queries
in expectation on some input. This holds with unlimited adaptivity
and local computation.
\end{theorem}

\begin{proof}
Partition $V=B\mathbin{\dot\cup} A$ as evenly as possible, placing $B$
first in the supplied order. For $S\subseteq V$ set
\[
 x=|S\cap A|,\qquad y=|B\setminus S|,\qquad f_0(S)=\min\{x,y,2\}.
\]
All prefixes have $x=0$ or $y=0$. The marginal of adding an element of
$A$ is $\one_{x<\min\{y,2\}}$, and that of adding an element of $B$ is
$-\one_{y\le\min\{x,2\}}$. Both are nonincreasing under inclusion.

For each $a\in A$, $b\in B$, put $T=(B\setminus\{b\})\cup\{a\}$ and
lower $f_0(T)=1$ to zero, obtaining $f_T$. To check submodularity it
suffices to check the elementary squares, since diminishing returns along
one-element inclusions telescope. Only squares with $T$ on the left can
lose slack. For $i\in T$ and $j\notin T$ write
$\alpha=\one_{i\in B}$ and $\beta=\one_{j\in A}$. Then
\[
 f_0(T-i)=\alpha,\qquad f_0(T+j)=\beta,\qquad
 f_0(T-i+j)=\min\{2,\alpha+\beta\}=\alpha+\beta .
\]
Here $-i$ and $+j$ denote deletion and insertion. Hence
$f_T(T)+f_T(T-i+j)=f_T(T-i)+f_T(T+j)$, as required.
Each of the $p$ alternatives adds just its own $T$ to the zero sets.

Run the algorithm with the same random coins on $f_0$ and $f_T$.
Until it asks for $T$, all replies agree. If $E_T$ is the event of
querying $T$ on $f_0$, and $G_T$ is the event of outputting the family
of $f_T$ on $f_0$, then
\[
 1-\epsilon\le\Pr(E_T)+\Pr(G_T).
\]
The events $G_T$ are disjoint and their union is an error on $f_0$.
Summing gives the claimed bound on the expected number of distinct
sets queried on $f_0$.
\end{proof}

At width $w$, the same argument gives an expected round lower bound of
$((1-\epsilon)p-\epsilon)/w$. In particular, for fixed error below
$1/2$ and $w=O(n^2/\log n)$, \cref{prop:balanced} gives the optimal
order of depth for decoding a supplied chain on $n$ singleton blocks.
Even with unlimited width, decoding in one batch is costly.

\paragraph{Basis exchanges.}
The same examples have a matroid interpretation. The function
$r(S)=|S\cap B|+f_0(S)$ is the rank of the direct sum of a free matroid
on $B$ and a uniform matroid of rank $\min\{2,|A|\}$ on $A$, truncated
to rank $|B|$. Replacing $f_0$ by $f_T$ lowers only the rank of $T$.
Monotonicity persists since all proper subsets of $T$ have rank at most
$|B|-1$. The new function is still integral, normalized and submodular,
and bounded above by cardinality, so it is a matroid rank function.
The basis $B$ survives, but exactly one exchange $B-b+a$ ceases to be
a basis. Thus the argument also bounds the rank queries needed to learn
the entire fundamental graph of a given basis.

\subsection{One additional batch}

\begin{theorem}\label{thm:one}
Suppose that every prefix of the given order on $n$ elements is known
to have value zero and that $f$ takes values in $\{0,1,2\}$. Recovering
all minimizers in one further batch requires exactly $2^n-n-1$
queries deterministically, and at least $(1-2\epsilon)(2^n-n-1)$ in
expectation for error $\epsilon<1/2$ on every input.
\end{theorem}

\begin{proof}
There are $2^n-n-1$ unknown entries, so querying all of them suffices.
Fix any nonprefix $T$. Let $p$ be the last element of $T$ and $q$ the
first outside $T$. Thus $q$ precedes $p$. Consider the two functions
\begin{align*}
 g_T(S)&=\one_{\{p\in S,\ T\nsubseteq S\}}
           +\one_{\{q\notin S,\ S\nsubseteq T\}},\\
 g_T^+(S)&=g_T(S)+\one_{\{S=T\}}.
\end{align*}
Both vanish on every prefix. The first term of $g_T$ is
$\one_{p\in S}-\one_{T\subseteq S}$, a modular function minus a
supermodular one. The second has the same form after taking complements.

Raising the value at $T$ can only hurt a submodular inequality for
incomparable sets whose union or intersection is $T$. For a union equal
to $T$, both sets are proper subsets of $T$, and on such subsets the
function $g_T$ is $\one_{p\in S}$. This modular formula gives value one
also at their union after the change. For an intersection equal to $T$,
the analogous formula on strict supersets is $\one_{q\notin S}$, again
giving one at $T$. This proves submodularity of $g_T^+$.

The two families differ at $T$ alone. Coupling the coins shows that
the batch must contain $T$ with probability at least $1-2\epsilon$.
The batch distribution is the same for every $T$ because the supplied
order and all prefix answers are fixed. Sum over nonprefixes.
\end{proof}

The distinction between the last two proofs matters. The quadratic
bound uses one reference oracle for every possible change. The exponential
bound uses a different pair for each $T$, which is legitimate only
because the batch is chosen before any new answer arrives.

\section{Functions with few distinct values}\label{sec:small}

The lower bounds above already hold on three values. We now give
matching query bounds on this class without any chain as input.
The key is to solve many problems with one inclusion and one exclusion
simultaneously. We use the augmentation by nonpositive marginals of
Chakrabarty et al.~\cite[Algorithm 1]{CGJS23}. The upper endpoint of an
interval tells us when its lower endpoint alone suffices as a starting
set.

\begin{lemma}[An interval minimizer from one batch]\label{lem:interval}
Suppose $f$ takes at most three distinct real values. For $L\subseteq H$
write $[L,H]=\{X:L\subseteq X\subseteq H\}$ and put
\[
 A(L,H)=L\cup\{i\in H\setminus L:f(L+i)\le f(L)\}.
\]
A minimizer on $[L,H]$ is $H$ if $f(H)<f(L)$, and $A(L,H)$ otherwise.
\end{lemma}

\begin{proof}
Let $Z$ minimize on the interval. For any $X\in[L,Z]$,
submodularity applied to $Z$ and $X\cup(H\setminus Z)$ gives
\begin{equation}\label{eq:room}
 f(X)+f(H)\le f(Z)+f\big(X\cup(H\setminus Z)\big).
\end{equation}
If both endpoints are suboptimal, taking $X=L$ shows that some value
exceeds both endpoint values. Both must therefore equal the middle
value. Moreover, \eqref{eq:room} excludes the largest value throughout
$[L,Z]$, so $Z\subseteq A(L,H)$. Every element of $A(L,H)\setminus Z$
has nonpositive marginal at $L$ and hence at any superset of $L$ to
which it can be added. Adding them to $Z$ preserves optimality.

If an endpoint is optimal, the rule either returns the better endpoint
$H$ or starts from an optimal $L$, in which case the same marginal
argument applies.
\end{proof}

\begin{theorem}[Two batches for the whole family]\label{thm:three}
For a submodular function taking at most three real values, one batch of
at most $n+2$ queries finds a minimizing set. One further query gives
its value. Two batches with $O(n^2)$ total queries suffice for the full
output of \cref{thm:main}, with $O(n^3)$ local work including writing
the sets.
\end{theorem}

\begin{proof}
Use \cref{lem:interval} on $[\varnothing,V]$ for the first two claims.
For the full output consider every nonempty interval with
\[
 L\in\{\varnothing\}\cup\{\{i\}:i\in V\},\qquad
 H\in\{V\}\cup\{V\setminus\{j\}:j\in V\}.
\]
Query all sets of size at most two, $V$, and every $V\setminus\{j\}$
in the first batch. This supplies the data in \cref{lem:interval}
for every interval at once. Query the selected witnesses in the second
batch. There are at most $(n+1)^2$ of them.

Let $c$ be the unrestricted minimum. Force $i$ out if the minimum
subject to including $i$ exceeds $c$, and force $j$ in if the minimum
subject to omitting $j$ exceeds $c$. For distinct $i,j$ impose $i\to j$
if the minimum subject to both requirements exceeds $c$. These are
precisely the valid constraints of these forms. To see sufficiency,
the minimizers are closed under unions and intersections by
submodularity. Their intersection consists of the forced-in elements.
For each allowed $i$, the intersection of all minimizers containing $i$
consists of $i$ and its required elements. A set satisfying the rules
is the union of the first intersection and the latter intersections for
its members, so it minimizes $f$. Testing and writing each witness takes
$O(n)$ work.
\end{proof}

With at most two values, the endpoints of any interval already determine
its minimum by \eqref{eq:room}. The same construction then needs only
the empty set, the full set, singletons and their complements in one
batch. This linear order is necessary, since
$f_R(S)=\one_{S\nsubseteq R}$ gives $2^n$ different minimizing families
with binary replies.

\begin{proposition}[The cost of reporting the minimum]\label{prop:value}
On functions valued in $\{0,1,2\}$, one batch for the minimum value
requires all $2^n$ queries deterministically and at least
$(1-2\epsilon)2^n$ in expectation for error $\epsilon<1/2$.
With arbitrary adaptivity, finding one minimizer or reporting the
minimum value requires $\Omega(n)$ worst-case queries for error $1/3$.
\end{proposition}

\begin{proof}
Use the hidden-set family of Harvey~\cite[Theorem 5.7]{Harvey08} and
Chakrabarty et al.~\cite[\S4]{CLSW}, up to translation. For each
$T\subseteq V$, let
\[
 d_T(S)=\one_{T\nsubseteq S}+\one_{S\nsubseteq T},\qquad
 d_T^+(S)=d_T(S)+\one_{\{S=T\}}.
\]
The two summands are submodular. On strict subsets and on strict
supersets of $T$, $d_T$ is constant one. The union and intersection
argument of \cref{thm:one} proves submodularity after raising the value
at $T$, including when $T$ is an endpoint. The minima are zero and one,
respectively. With common coins, a correct distinction on both inputs
requires querying $T$. Summing the resulting probabilities gives the
one-batch bound.

For a worst-case budget of $s$ queries, fix the coins and serialize
each batch. The ternary decision tree has at most $3^s$ leaves and at
most $(3^s-1)/2$ internal nodes. Since $d_T$ has unique minimizer $T$,
the tree finds a minimizing set for at most $3^s$ choices of $T$.
For the value task, the tree can query $T$ on $d_T$ only if some
internal node is labeled $T$. Averaging over the coins requires at least
$(2/3)2^n$ successful choices for the first task and at least
$(1/3)2^n$ queried choices for the second. Both imply $s=\Omega(n)$.
\end{proof}

Thus on three values a minimizing set can be inferred without evaluating
it. The second batch evaluates that set, or all the witnesses needed to
reconstruct the family. The latter task costs quadratically many queries
even if the minimum value and a whole chain of minimizers are supplied.

\subsection{Where the one-batch guarantee ends}

\begin{theorem}[Four values]\label{thm:four}
For submodular functions taking at most four real values, two batches
still suffice for the full output with $O(n^2)$ queries and $O(n^3)$
local work. For a single minimizing set and its value, two batches of
$O(n)$ queries suffice. Even finding one minimizing set in one batch now requires
at least $(1-2\epsilon)(2^n-2)$ expected queries for per-input error
$\epsilon<1/2$.
\end{theorem}

\begin{proof}
For each interval $[L,H]$ used in \cref{thm:three}, form the two sets
\[
 A=A(L,H),\qquad
 D=H\setminus\{j\in H\setminus L:f(H-j)\le f(H)\}.
\]
The first grows $L$ and the second shrinks $H$. For $L\ne H$ also form
\[
 C=L\cup\{i\in H\setminus L:f(L+i)<\max_{j\in H\setminus L} f(L+j)\}.
\]
Query all three candidates in the second batch. For the first batch
it suffices to query all sets of size or co-size at most two.

Suppose neither $A$ nor $D$ minimizes on this interval. Let $Z$ be its
inclusionwise largest minimizer, which exists by closure under union.
If $Z\subseteq A$, adding $A\setminus Z$ to $Z$ would preserve
optimality, contradicting the assumption. By complementation, $D\subseteq Z$
is also impossible. Thus there are $i\in Z\setminus L$ and
$j\in H\setminus Z$ with
\[
 f(L+i)>f(L)>f(Z),\qquad f(H-j)>f(H)>f(Z).
\]
The endpoint inequalities follow because an optimal endpoint would
make the corresponding augmentation optimal.

For $L\subseteq X\subseteq Z\subseteq Y\subseteq H$, the argument
of \eqref{eq:room} gives
\[
 f(X)+f(Y)\le f(Z)+f\big(X\cup(Y\setminus Z)\big).
\]
Take $X=L+i$ and $Y=H-j$. Some value exceeds both $f(X)$ and $f(Y)$,
so the four levels must be
\[
 \mu=f(Z)<a=f(L)=f(H)<b=f(X)=f(Y)<c=\max f,\qquad
 c\ge 2b-\mu .
\]
Every $t\in Z\setminus L$ satisfies $f(L+t)<c$ by \eqref{eq:room}.
For $t\in H\setminus Z$, maximality gives $f(Z+t)>f(Z)$, so diminishing
returns gives $f(L+i+t)>b$. If $f(L+t)<c$, submodularity would give
\[
 b<f(L+i+t)\le f(L+i)+f(L+t)-f(L)\le 2b-a<c,
\]
which leaves no possible value. Thus every outside element has
$f(L+t)=c$, and $C=Z$. This proves the upper bound by the same
interval reconstruction as in \cref{thm:three}. For a single minimizing
set and its value use only $[\varnothing,V]$, querying the endpoints,
singletons and their complements in the first batch and at most three
sets in the second.

For the lower bound, take any nonempty proper $T$. Double each of
$d_T,d_T^+$ from \cref{prop:value} and lower both endpoint values
from two to one. Submodularity is preserved as in \cref{lem:greedy}.
The resulting functions take values in $\{0,1,2,4\}$ and differ only at
$T$. The first has unique minimizer $T$, and the second has precisely
the two endpoints as minimizers. Coupling the coins forces a query to
each such $T$ with probability at least $1-2\epsilon$.
\end{proof}

The argument extends by allowing the two augmentations to start a few
elements away from the endpoints. The useful case is when both searches
can keep increasing the value. They must then reach the same level.

\begin{corollary}\label{cor:levels}
For fixed $d\ge4$ and at most $d$ distinct real values, two batches
suffice with $O_d(n^{d-3})$ queries for one minimizer and its value,
or $O_d(n^{d-2})$ for the whole family.
\end{corollary}

\begin{proof}
On each interval retain $C$ from \cref{thm:four} when $L\ne H$.
For every $E\subseteq H\setminus L$ of size at most $d-4$, also try
$A(L\cup E,H)$ and the deletion rule $D(L,H\setminus E)$.

Suppose all these augmentations and deletions fail. Let $Z$ again
be the largest minimizer. Both endpoints are suboptimal. Starting at
$L$, we can take $d-3$ strictly increasing steps in value by adding
elements of $Z$ one at a time. Indeed, after at most $d-4$ steps at a
set $P$, if no such step exists, $A(P,H)$ contains $Z$ and is optimal.
Dually, we can take $d-3$ strictly increasing steps from $H$ by
deleting elements outside $Z$. If we got stuck at $Q$, the deletion
rule would return a subset of $Z$ obtained by removing elements of
nonpositive deletion cost, hence another minimizer. By \eqref{eq:room} and its complement,
neither path visits the highest value. Each visits $d-2$ distinct levels
above $f(Z)$, so both end at the second highest value $b$, say at
$X\subseteq Z\subseteq Y$. As before, $c=\max f\ge 2b-f(Z)$.
For $t\in H\setminus Z$,
\[
 b<f(X+t)\le b+f(L+t)-f(L).
\]
The middle term must equal $c$. If $f(L+t)\le b$, the right side
would be at most $2b-f(L)<c$. Thus $f(L+t)=c$.
For $t\in Z\setminus L$ we have $f(L+t)<c$. Hence $C=Z$.

For all the intervals in \cref{thm:three} together, the first batch
needs only sets of size or co-size at most $d-2$. The second tests
$O_d(n^{d-4})$ candidates per interval. On $[\varnothing,V]$ alone
the first threshold drops to $d-3$, giving the single-set bound.
\end{proof}

\section{Scope of verification}\label{sec:scope}

The \href{https://github.com/zxcipo753/deterministic-near-linear-depth-strongly-polynomial-sfm}{companion Lean~4 formalization}
proves the oracle part of \cref{thm:main}. For each $n\ge2$ it fixes a
deterministic adaptive strategy before the real-valued submodular oracle
is specified. On the same run it proves correctness of the minimum, the
witness and the family representation, and bounds the number of rounds
by $120002\,n\log(n+2)$, the width by $n+1$ and the queries by $(n+1)$
times the number of rounds. It also verifies bounded recentering
trajectories and the downward sweep of \cref{prop:decode}. The rational
decoder \texttt{terminalBirkhoffComp} is verified assuming submodularity,
block-constant minimizers and zero total prefix excess on a nonempty
block partition.

The oracle strategy may choose separated points by existence and uses
integer ceilings for grid thresholds. The dyadic implementation and
its operation and bit-length bounds are analyzed in \cref{sec:strong}.
No end-to-end equivalence or correctness theorem is claimed for the
separately tested executable \texttt{sfmSolveComp}. The balanced
schedule, lower bounds and results for functions with few values in
\cref{sec:output,sec:small} are proved here analytically.

The accompanying \texttt{verify.py} uses exact rational arithmetic. It
checks the scalar estimates, exercises both descent and the optional
shortcut, compares decoded families with finite tables, and tests the
interval rules and the pairs of functions used for the lower bounds.
These tests concern finite instances. None is required for the proofs.

\paragraph*{Author contributions and use of AI.}
Qian Peng and Peiwei Wu conceived the research program, shaped the
framework and proof strategy, and take responsibility for the content of
the paper. AI assistants (Antigravity and Codex) contributed to proof
exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\end{document}